\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=151mm,textheight=232mm,headheight=14pt,headsep=7mm,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,booktabs}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage[shortlabels]{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[unicode,bookmarksnumbered,hidelinks,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Nonvanishing and linear independence of finite zeta values at odd weights},
  pdfauthor={Junrong Luo},pdfsubject={Number theory}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\LARGE Nonvanishing and linear independence\\of finite zeta values at odd weights}
\author{Junrong Luo}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For each odd integer $j\ge3$, put $z_{j,p}=B_{p-j}/j\bmod p$ for primes
$p>j$, where $B_n$ is the $n$th Bernoulli number. Let $z_j$ be the
class of $(z_{j,p})_p$ in
$\mathcal A=(\prod_p\mathbb F_p)/(\bigoplus_p\mathbb F_p)$.
Uniformly for primitive integer triples $(a_0,a_3,a_5)$ of height
$H=\max\{|a_0|,|a_3|,|a_5|\}$, we prove that
$a_0+a_3z_{3,p}+a_5z_{5,p}\ne0$ for at least
$(0.02811414-7.078(\log H)/X-o(1))\pi(X)$ primes $7\le p\le X$,
where the triple may vary with $X$. In particular, $1,z_3,z_5$ are
linearly independent over $\mathbb Q$, the element $z_5$ is nonzero,
and the space of finite multiple zeta values of weight five has
dimension one. As the weight
grows, the $\mathbb Q$-span of $1$ and
the values $z_j$ with odd $j\le J$ has dimension $\gg (J/\log J)^{1/2}$, and
for every fixed finite-dimensional $\mathbb Q$-subspace $U$ of
$\mathcal A$, the number of odd $j\le J$ with $z_j\notin U$ is
$\gg (J^2/\log J)^{1/3}$. Both asymptotic lower bounds continue to hold
after restriction to any set of primes of positive upper relative density.
\end{abstract}

\section{Introduction}

\subsection{Bernoulli numbers and finite multiple zeta values}
Let $p\ge7$ be a prime. By Kummer's criterion, $p$ is irregular if and
only if it divides the numerator of at least one of the Bernoulli numbers
\[
 B_2,B_4,\ldots,B_{p-5},B_{p-3}.
\]
Here and throughout the paper, divisibility of a Bernoulli number refers
to its numerator. As $p$ varies, entries standing at a fixed distance
from the right end of this list share a common Galois-theoretic meaning.
Let $A_p$ denote the $p$-Sylow subgroup of the ideal class group of
$\mathbb Q(\mu_p)$, and write $A_p^{(j)}$ for the eigenspace on which
$\operatorname{Gal}(\mathbb Q(\mu_p)/\mathbb Q)$ acts through the $j$th
power of the Teichm\"uller character. For every odd integer $j$ with
$3\le j\le p-2$, the Herbrand--Ribet theorem \cite{Herbrand,Ribet}
(see also \cite{Sharifi}) states that
\[
 p\mid B_{p-j} \quad\Longleftrightarrow\quad A_p^{(j)}\ne0.
\]
Holding $j$ fixed therefore asks about the vanishing of the same
eigenspace $A_p^{(j)}$ across all primes $p>j$. Already for $j=3$,
divisibility of $B_{p-3}$ by $p$ characterises Wolstenholme primes
\cite{McIntosh}, and proving that there are infinitely many primes $p$
with $p\nmid B_{p-j}$ remained open for every odd $j\ge3$ until recently.

This divisibility problem also lies at the centre of the arithmetic of
finite multiple zeta values. Following Kaneko and Zagier \cite{KZ}, put
\[
 \mathcal A=\left(\prod_p\mathbb F_p\right)\bigg/
                \left(\bigoplus_p\mathbb F_p\right),
 \qquad z_{j,p}=\frac{B_{p-j}}j\bmod p,\qquad
 z_j=(z_{j,p})_p\in\mathcal A.
\]
In defining elements of $\mathcal A$, we disregard the finitely many
primes at which a given formula is undefined. The rational numbers embed
diagonally in $\mathcal A$ by reduction modulo $p$. In this language,
$z_j\ne0$ is equivalent to the existence of infinitely many primes
$p>j$ with $p\nmid B_{p-j}$. Likewise, we call $z_j$ irrational if
$z_j\notin\mathbb Q$, meaning that for every $r\in\mathbb Q$ there are
infinitely many primes $p$ with $z_{j,p}\ne r$.

For an index $\mathbf k=(k_1,\ldots,k_r)$ of positive integers, consider
the finite multiple harmonic sums modulo $p$ studied by Hoffman
\cite{Hoffman}, Zhao \cite{Zhao2008,Zhao2015} and Kaneko and Zagier
\cite{KZ},
\begin{equation}\label{eq:fmzv}
 h_p(\mathbf k)=\sum_{p>n_1>\cdots>n_r>0}
       \frac{1}{n_1^{k_1}\cdots n_r^{k_r}}\pmod p,\qquad
 h(\mathbf k)=(h_p(\mathbf k))_p\in\mathcal A.
\end{equation}
The weight of $\mathbf k$ is $k_1+\cdots+k_r$, and we write
$\mathcal Z_{\mathcal A,w}$ for the $\mathbb Q$-subspace of $\mathcal A$
spanned by the elements $h(\mathbf k)$ of weight $w$. Every single sum
$h(j)$ vanishes by the power sum formula, whereas for odd $j\ge3$ the
depth-two sum $h(j-1,1)$ equals $jz_j$ (see \cite[Theorem~3.1]{Zhao2008},
\cite[Theorem~6.1]{Hoffman} and Lemma~\ref{lem:weight} below). In the
notation of Kaneko and Zagier \cite[Examples~5 and~7]{KZ}, one has
$z_j=Z_{\mathcal A}(j)$. Their main conjecture predicts a
weight-preserving $\mathbb Q$-algebra isomorphism between the algebra
$\mathcal Z_{\mathcal A}$ of finite multiple zeta values and the algebra
of real multiple zeta values modulo the ideal generated by $\zeta(2)$,
under which $z_j$ corresponds to the class of $\zeta(j)$.

Under this conjectural isomorphism, Zagier's dimension conjecture for
real multiple zeta values translates into the prediction of Zagier and
Zhao \cite[eq.~(6)]{KZ}, \cite[Conjecture~8.1]{Zhao2015} that
$\dim_{\mathbb Q}\mathcal Z_{\mathcal A,w}=d_{w-3}$ for all $w\ge3$,
where the integers $d_k$ are defined by
$\sum_{k\ge0}d_kX^k=(1-X^2-X^3)^{-1}$. In particular, $d_0=d_2=1$, so
both $\mathcal Z_{\mathcal A,3}$ and $\mathcal Z_{\mathcal A,5}$ are
expected to be one-dimensional. On the side of upper bounds, elementary
relations already give
\[
 \mathcal Z_{\mathcal A,3}=\mathbb Q z_3,\qquad
 \mathcal Z_{\mathcal A,5}=\mathbb Q z_5
\]
(see \cite[Theorem~7.1]{Hoffman} and Lemma~\ref{lem:weight}). In
arbitrary positive weight, Seki \cite[Theorem~A]{SekiBasis} recently
proved that the family of indices proposed by Zhao
\cite[Conjecture~8.1(ii)]{Zhao2015} spans $\mathcal Z_{\mathcal A,w}$.
Establishing nontrivial lower bounds on $\dim_{\mathbb Q}\mathcal Z_{\mathcal A,w}$,
on the other hand, requires ruling out unexpected $\mathbb Q$-linear
relations among finite multiple zeta values. Already in weight five, this
comes down to showing that $z_5\ne0$. In this context,
Seki \cite[Conjecture~3]{Seki} conjectured that $z_j\ne0$ for every odd
$j\ge3$, and posed the question of proving nonvanishing for at least one
odd $j\ge3$ \cite[Problem~1]{Seki}.

Recent work has brought rapid progress in low weight. Matsusaka
\cite[Theorem~1.1]{Matsusaka} answered Seki's problem by introducing a
determinant method and proving that at least one of $z_3$ and $z_5$ is
nonzero. Bachmann \cite{Bachmann} then sharpened the method to prove
that $z_3\ne0$, showing that there are infinitely many non-Wolstenholme
primes. Quantitative avoidance of rational residues by $B_{p-3}$, including
targets varying with the cutoff $X$, was subsequently studied by Tuma
\cite{Tuma} and Ogarko \cite{Ogarko}. In particular, Ogarko
\cite[Theorem~10]{Ogarko} proved a lower limit greater than $0.29463$
for the proportion of primes $p\le X$ at which $B_{p-3}$ differs from a
rational target of logarithmic height $o(X)$, while Tuma
\cite[Theorem~10]{Tuma} also gave a linear height trade-off for
arbitrary primitive integer pairs.

These results settle weight three, yet they leave open whether $B_{p-5}$
might vanish modulo $p$ for all sufficiently large primes, whether
$1,z_3,z_5$ satisfy any nontrivial rational linear relation, and how
rapidly the $\mathbb Q$-linear span of the finite odd zeta values $z_j$
grows with the weight. In this paper we study rational linear relations
among $1,z_3,z_5$, the growth of the dimension of the rational span of
the finite odd zeta values, and the number of irrational values among
them.

\subsection{Main results}
For any set $E$ of primes, write $\underline d(E)$ and $\overline d(E)$
for the lower and upper limits of $\#\{p\le X:p\in E\}/\pi(X)$ as
$X\to\infty$, respectively. Our first result bounds the proportion of
primes at which a linear form in $1,z_3,z_5$ is nonzero, uniformly
in its coefficients.

\begin{theorem}\label{thm:A}
There exists a function $\varepsilon(X)\to0$ as $X\to\infty$ such that
for every $X\ge7$ and every primitive vector
$\mathbf a=(a_0,a_3,a_5)\in\mathbb Z^3\setminus\{\mathbf0\}$ of height
$H=\max\{|a_0|,|a_3|,|a_5|\}$ we have
\[
 \frac{\#\{7\le p\le X:a_0+a_3z_{3,p}+a_5z_{5,p}\ne0
                 \text{ in }\mathbb F_p\}}{\pi(X)}
 \ge 0.02811414-7.078\,\frac{\log H}{X}-\varepsilon(X).
\]
\end{theorem}

In particular, the lower limit is at least $0.02811414$ for every
family of primitive vectors $\mathbf a_X$ with $\log H_X=o(X)$, even if $\mathbf a_X$ is
chosen after all the residues $z_{3,p},z_{5,p}$ for $7\le p\le X$
are known. Taking a primitive representative of any fixed nonzero
$(c_0,c_3,c_5)\in\mathbb Q^3$ gives
\[
 \underline d\{p:c_0+c_3z_{3,p}+c_5z_{5,p}\ne0\}\ge0.02811414.
\]
Thus $1,z_3,z_5$ are linearly independent over $\mathbb Q$, proving
in particular Seki's conjecture for $j=5$. By Lemma~\ref{lem:weight},
$\dim_{\mathbb Q}\mathcal Z_{\mathcal A,5}=1$ and the sum of
$\mathbb Q$, $\mathcal Z_{\mathcal A,3}$ and $\mathcal Z_{\mathcal A,5}$
in $\mathcal A$ is direct.

We next allow the weight to vary. For the classical Riemann zeta
function, Rivoal \cite[Th\'eor\`eme~1]{BR} proved that the rational
vector space spanned by $1$ and the odd zeta values $\zeta(j)$ with
$3\le j\le J$ has dimension $\gg \log J$, and Fischler
\cite[Theorem~1]{Fischler} subsequently improved this lower bound to
order $(J/\log J)^{1/2}$. Seki \cite[\S5]{Seki} suggested investigating
the analogous irrationality questions in $\mathcal A$. Put
$I_J=\{j:3\le j\le J,\ j\text{ odd}\}$. In the finite setting we obtain
a lower bound of the same order for the dimension.

\begin{theorem}\label{thm:B}
As $J\to\infty$ we have
\[
 \dim_{\mathbb Q}\langle 1,z_j:j\in I_J\rangle
                 \gg \left(\frac J{\log J}\right)^{1/2}.
\]
\end{theorem}

If all but $s$ of the values $z_j$ with $j\in I_J$ belonged to
$\mathbb Q$, then $\langle 1,z_j:j\in I_J\rangle$ would have dimension
at most $s+1$, so Theorem~\ref{thm:B} already forces
$s\gg (J/\log J)^{1/2}$. By discarding the exceptional weights at the
start of the construction, we obtain a larger exponent, and the bound
remains valid when $\mathbb Q$ is replaced by any fixed
finite-dimensional $\mathbb Q$-subspace of $\mathcal A$.

\begin{theorem}\label{thm:C}
There is an absolute constant $c_*>0$ such that for every fixed
finite-dimensional $\mathbb Q$-subspace $U$ of $\mathcal A$,
\[
 \#\{j\in I_J:j>c_*J,\ z_j\notin U\}
                 \gg \left(\frac{J^2}{\log J}\right)^{1/3}
\]
for all sufficiently large $J$. The implied constant is absolute.
\end{theorem}

In particular, taking $U=\mathbb Q$ shows that $\gg (J^2/\log J)^{1/3}$
of the values $z_j$ with $j\in I_J$ are irrational, and the same lower
bound holds modulo $U=\mathbb Q+\mathbb Q z_3+\mathbb Q z_5$.
Because the count in Theorem~\ref{thm:C} runs over fixed odd integers
$j$, each such $j$ satisfies $z_j\notin U$, and in particular $z_j\ne0$,
so that $p\nmid B_{p-j}$ for infinitely many primes $p$.

Since $\mathcal A$ has zero divisors, linear independence in $\mathcal A$
is not automatically preserved under multiplication by a nonzero element.
In \S\ref{sec:deductions} we prove a refined version of
Theorems~\ref{thm:B} and~\ref{thm:C} (Proposition~\ref{prop:restrict})
that holds after restriction to any set of primes $E$ of positive upper
relative density, with explicit dependence on $\overline d(E)$.
Combining this result with the fixed-coefficient case of
Theorem~\ref{thm:A} allows us
to multiply by any fixed nonzero rational combination $u=c_0+c_3z_3+c_5z_5$
(Corollary~\ref{cor:product}). For $u=z_5$, the products $z_5z_j$ lie in
$\mathcal Z_{\mathcal A,j+5}$, yielding the same two lower bounds for
this family of even-weight products and showing that for
$\gg (J^2/\log J)^{1/3}$ odd integers $j\le J$, the primes with
$p\nmid B_{p-5}B_{p-j}$ have positive upper relative density.

\subsection{Method of proof and organisation of the paper}
Our arguments build on the determinant method introduced by Matsusaka
\cite{Matsusaka} and developed in \cite{Bachmann,Tuma,Ogarko}. For odd
$j\ge3$, the sum of $t^{-j}$ over the interval $p/4<t<p/3$ is congruent
modulo $p$ to an explicit rational multiple of $B_{p-j}$. Adjoining the
reflected interval $(2p/3,3p/4)$ with the opposite sign and translating
by an integer $a$ produces boundary terms that assemble into rational
numbers $H_{a,j}$ independent of $p$. Taking products of even and odd
rational functions with poles at $\{\pm1,\ldots,\pm m\}$ then yields a
matrix $M$ with rational entries. In weight three, for $b\in\mathbb Q$
and a prime $p>4m$ at which $b$ is integral and
$B_{p-3}\equiv b\pmod p$, the reduction of $M$ modulo $p$ is a sum of at most $|I_p^*|$ rank-one matrices indexed by the
integers in $(p/4,p/3)$, forcing a high power of $p$ to divide every
sufficiently large minor. The central problem is to exhibit a single
nonzero minor over $\mathbb Q$ whose denominator is small enough to
conflict with these $p$-adic lower bounds across a broad range of
primes.

In weight five a new obstacle arises. Under the congruence
$B_{p-5}\equiv \alpha B_{p-3}+\beta\pmod p$, the translation formula
still contains the residue $B_{p-3}$. Placing the coefficient
of $B_{p-3}$ in a second block of columns allows a single column
operation modulo $p$ to restore the translation formula on every row,
while using the same rational minor at all primes for a given scale.
Because the remaining column
block still contributes to the rank modulo $p$, primes exceeding
$4\ell$ (where $\ell$ is the largest pole index in the weight-five
construction) alone no longer suffice for a positive density bound, and
we must also extract rank information when two poles $-c$ and $b=p-c$
coincide modulo $p$. Following the treatment of reflected pole pairs in
\cite{Tuma,Ogarko}, we handle each colliding pair jointly in local
coordinates, adapting the row and column transformations so that they
remain compatible across both column blocks.

For a given $X$, we apply the same rational coefficients across all
primes and across six recursively chosen scales in weight five. Only the
rows of orders three and four involve these coefficients, so clearing
denominators on those rows alone yields the height term in
Theorem~\ref{thm:A}. To cover primes dividing the denominators without
weakening the local bounds, we first prove the unconditional valuation
estimates over the Gauss valuation ring in two indeterminates and then
specialise.

For growing weight, we prove a uniform upper density estimate
(Theorem~\ref{thm:affine}) for the primes at which the residue vector
$(z_{j,p})_{j\in T}$, indexed by the odd weights $T$ remaining after
omitting an initial range and a set $S$ of $s$ weights, falls into a
prescribed rational affine subspace $V$ of dimension at most $H-1$.
Applying Hasse derivatives of $d$ distinct even orders and multiplying
by $e$ monomials produces $de$ main rows for each even basis function
$E_{a,r}$ from a single generating series built from the series $H_b$
of the $H_{b,j}$, evaluated on a common set of columns. Each omitted
weight $j\in S$ affects only a short window of powers of length at most
$2d+e$, compressing the number of auxiliary rows and yielding the term
$s^3/J^2$ in \eqref{m:affine}. To keep the $p$-adic denominators
controlled despite the higher-order derivatives, we shorten the sums
$H_b$ in blocks of consecutive columns at a small rank cost before
bounding the minor. Setting $s=0$ in Theorem~\ref{thm:affine} then
yields Theorem~\ref{thm:B}, while omitting the $s$ weights with
$z_j\notin U$ and balancing against the $s^3/J^2$ term gives the larger
exponent in Theorem~\ref{thm:C}.

The paper is organised as follows. In \S\ref{sec:translation} we collect
the low-weight reductions for $\mathcal Z_{\mathcal A,3}$ and
$\mathcal Z_{\mathcal A,5}$, prove the translation formula on
$(p/4,p/3)$, and record the rational interpolation identity underlying
our corank bounds. Section~\ref{sec:three} gives a uniform estimate for
rational targets in weight three. In \S\ref{f:five} we prove the local
estimate for the two blocks of columns in weight five and combine six
scales to complete the proof of Theorem~\ref{thm:A}.
Section~\ref{m:section} establishes
Theorem~\ref{thm:affine} for rational affine subspaces of arbitrary
weight ranges. Finally, \S\ref{sec:deductions} derives
Proposition~\ref{prop:restrict}, Theorems~\ref{thm:B} and~\ref{thm:C},
and Corollary~\ref{cor:product} on products with a prescribed factor.
\section{Bernoulli numbers and translated sums}\label{sec:translation}

In this section we establish the three auxiliary ingredients used
throughout the paper. We first recall and prove the low-weight
reductions for $\mathcal Z_{\mathcal A,3}$ and $\mathcal Z_{\mathcal A,5}$,
then derive the translation formula on the signed interval
$(p/4,p/3)\cup(2p/3,3p/4)$, and finally record how this formula pairs
products of even and odd rational functions together with the
corresponding rational interpolation identity.

\subsection{Sums of weight five}
Write $B_n(X)$ for the $n$th Bernoulli polynomial, defined by the
generating series
\[
 \frac{te^{Xt}}{e^t-1}=\sum_{n\ge0}B_n(X)\frac{t^n}{n!},
 \qquad B_n=B_n(0),
\]
so that $B_1=-1/2$. Comparing coefficients after multiplication by
$(e^t-1)/t$ shows by induction that $B_0,\ldots,B_{p-2}$ are
$p$-integral. We shall make repeated use of the standard identities
\begin{align*}
 B_n(X+1)-B_n(X)&=nX^{n-1},&
 B_n(1-X)&=(-1)^n B_n(X),\\
 \sum_{i=0}^{d-1}B_n\left(\frac{X+i}{d}\right)&=d^{1-n}B_n(X),
\end{align*}
which follow from subtraction, the substitution $t\mapsto-t$, and
summation of a geometric progression, respectively.

For an index $\mathbf k$ of positive integers, let $h_p(\mathbf k)$ be
the sum in \eqref{eq:fmzv} and $h(\mathbf k)$ its class in $\mathcal A$.
The next lemma records the special cases we need from Hoffman
\cite[Theorems~6.1 and~7.1]{Hoffman} (see also \cite[Theorem~3.1]{Zhao2008});
for completeness we include a short self-contained proof.

\begin{lemma}\label{lem:weight}
If $a,b\ge1$ are integers with $a+b=j$ odd, then
\begin{equation}\label{eq:depth}
 h(a,b)=(-1)^a\binom{j}{a}z_j.
\end{equation}
In addition, $\mathcal Z_{\mathcal A,3}=\mathbb Q z_3$ and
$\mathcal Z_{\mathcal A,5}=\mathbb Q z_5$.
\end{lemma}

\begin{proof}
Let $p>j+1$ be a prime. Summing the difference identity for Bernoulli
polynomials gives, in $\mathbb F_p$,
\[
 \sum_{m=1}^{n-1}m^{-b}
 =\frac{B_{p-b}(n)-B_{p-b}}{p-b},
\]
where the constant term cancels prior to reduction modulo $p$.
When we multiply by $n^{-a}$ and sum over $1\le n<p$, only the term of
degree $a$ in $n$ survives, since $\sum_{n=1}^{p-1}n^k\equiv0\pmod p$
whenever $p-1\nmid k$. This yields
\[
 h_p(a,b)=-\binom{p-b}{a}\frac{B_{p-j}}{p-b}
          =(-1)^a\binom ja\frac{B_{p-j}}j \quad\text{in }\mathbb F_p,
\]
which proves \eqref{eq:depth}. In particular, $h(j-1,1)=jz_j$.

Every depth-one sum $h(w)$ vanishes in $\mathcal A$, and the
substitution $n\mapsto p-n$ shows that reversing an index of odd weight
negates the corresponding sum. In weight three this immediately implies
$\mathcal Z_{\mathcal A,3}=\mathbb Q z_3$. For the depth-three indices of
weight five, expanding the vanishing products $h(1)h(3,1)$ and
$h(2)h(2,1)$ according to the position of the extra summation variable
and applying reversal gives
\begin{align*}
 2h(3,1,1)&=-h(4,1)-h(3,2),\\
 2h(2,2,1)&=-h(4,1)-h(2,3).
\end{align*}
Together with reversal, these identities express every depth-three sum of
weight five as a rational multiple of $z_5$.

To treat depth four, consider the polynomial
\[
 P(X)=\sum_{n=1}^{p-1}\frac1n\binom{X+n-1}{n}
       \in\mathbb F_p[X].
\]
Expanding $\binom{X+n-1}{n}=\frac{X}{n}\prod_{m=1}^{n-1}(1+X/m)$ shows
that the coefficient of $X^4$ in $P(X)$ is $h_p(2,1,1,1)$. On the other
hand, for every integer $a$ with $1\le a<p$, integrating
$((1-t)^a-1)/t$ from $0$ to $1$ over $\mathbb Q$ before reduction modulo
$p$ yields
\[
 P(-a)=\sum_{n=1}^a\frac{(-1)^n}{n}\binom an=-\sum_{n=1}^a\frac1n.
\]
Since $\deg P\le p-1$ and $p>6$, summing $a^{-4}P(-a)$ over $1\le a<p$
extracts $-[X^4]P(X)$, so that
\[
 [X^4]P(X)=-\sum_{a=1}^{p-1}a^{-4}P(-a)
      =h_p(4,1)+\sum_{a=1}^{p-1}a^{-5}=h_p(4,1)
\]
in $\mathbb F_p$. Hence $h(2,1,1,1)=h(4,1)=5z_5$. Expanding the zero
product $h(1)h(2,1,1)$ expresses $h(1,2,1,1)$ in terms of $3h(2,1,1,1)$
and depth-three sums, and reversal accounts for the remaining two
quadruples as well as the unique index $(1,1,1,1,1)$ of depth five.
\end{proof}

\subsection{The interval between a quarter and a third}
Following Bachmann \cite{Bachmann}, we work with the interval
\[
 I_p^*=(p/4,p/3)\cap\mathbb Z,\qquad
 S_j=\sum_{t\in I_p^*}t^{-j} \quad\text{in }\mathbb F_p,
\]
and adjoin its reflection $(2p/3,3p/4)$ with the opposite sign. To
record the four endpoints compactly, set
\[
 \mathcal D=\{1/3,2/3,1/4,3/4\},\qquad
 \epsilon_{1/3}=\epsilon_{2/3}=1,\quad
 \epsilon_{1/4}=\epsilon_{3/4}=-1,
\]
and define
\[
 W(x)=-\sum_{\delta<x}\epsilon_\delta,\qquad
 f(x)=\sum_{\delta\in\mathcal D}\frac{\epsilon_\delta}{x+\delta},
 \qquad K(j)=3^j-1-4^j+2^j.
\]
Throughout the paper, unqualified sums over $\delta$ run over
$\mathcal D$. Thus $W(x)$ takes the value $1$ on $(1/4,1/3)$, the value
$-1$ on $(2/3,3/4)$, and vanishes elsewhere away from $\mathcal D$.
For every integer $a\ge0$, put
\begin{equation}\label{eq:H}
 H_a(z)=\sum_{n=0}^{a-1} f(n-z),\qquad
 H_{a,j}=[z^{j-1}]H_a(z)
 =\sum_{i=1}^a\sum_\delta\frac{\epsilon_\delta}{(i-\delta)^j},
\end{equation}
where the last equality follows from the symmetry
$\epsilon_{1-\delta}=\epsilon_\delta$. For odd $j\ge3$, write
$y_{j,p}=B_{p-j}/(p-j)=-z_{j,p}$ in $\mathbb F_p$.

\begin{lemma}\label{lem:translation}
Let $p>\max(4m,3)$ be a prime. For all integers $0\le a\le m$ and
$1\le j<p-1$, we have
\begin{equation}\label{eq:translate}
 \sum_{1\le t<p} W(t/p)(t+a)^{-j}
 =H_{a,j}+(1-(-1)^j)S_j \quad\text{in }\mathbb F_p,
\end{equation}
where the sum includes only terms with $W(t/p)\ne0$. For every odd
integer $j$ with $3\le j<p-1$,
\begin{equation}\label{eq:moment}
 2S_j=K(j)y_{j,p} \quad\text{in }\mathbb F_p.
\end{equation}
In particular, $2S_3=10B_{p-3}$ and $2S_5=150B_{p-5}$ whenever $p>6$.
\end{lemma}

\begin{proof}
At $a=0$, substituting $t\mapsto p-t$ on the reflected interval
$(2p/3,3p/4)$ gives \eqref{eq:translate} immediately. For general
$a\le m$, write $W(t/p)$ as the signed sum of the four indicators of
$p\delta<t<p$. Translating $t$ by $a$ removes the first $a$ terms of
each interval $(p\delta,p)$ and appends a common block at the upper end
whose total contribution vanishes because $\sum_\delta\epsilon_\delta=0$;
in this computation we may assign the value $0$ to $0^{-j}$. The
removed arguments are congruent modulo $p$ to $n+\{-p\delta\}$ for
$0\le n<a$, where $\{\cdot\}$ denotes the fractional part. Since $p>3$,
the map $\delta\mapsto\{-p\delta\}$ permutes $\{1/3,2/3\}$ and permutes
$\{1/4,3/4\}$, preserving $\epsilon_\delta$. Collecting the removed
terms therefore produces $H_{a,j}$, proving \eqref{eq:translate}.

For \eqref{eq:moment}, set $n=p-j$. Summing $t^{n-1}$ over the four
intervals via the Bernoulli difference identity gives
\[
 2S_j=\sum_\delta\epsilon_\delta\frac{B_n(\delta)}{n}
 \quad\text{in }\mathbb F_p.
\]
Applying the distribution relation for $B_n$ with $d=3,4,2$ yields
\[
 \sum_\delta\epsilon_\delta B_n(\delta)
 =(3^{1-n}-1-4^{1-n}+2^{1-n})B_n.
\]
Reducing modulo $p$ and using Fermat's little theorem gives
\eqref{eq:moment}. Evaluating $K(3)=-30$ and $K(5)=-750$ and dividing
by $-3$ and $-5$, respectively, yields the two special cases.
\end{proof}

\subsection{Products of rational functions}
To turn \eqref{eq:translate} into a bilinear form whose reduction modulo
$p$ decomposes into rank-one pieces, we introduce the even and odd basis
functions
\[
 E_{a,r}(x)=(x+a)^{-r}+(-1)^r(x-a)^{-r},\qquad
 O_{a,r}(x)=(x+a)^{-r}-(-1)^r(x-a)^{-r}
\]
for positive integers $a$ and $r$. Any odd proper rational function $F$
whose poles lie in $\{\pm1,\ldots,\pm m\}$ admits a unique partial
fraction expansion $F=\sum_{a,j}F_{a,j}O_{a,j}$, read off from its
principal parts at the negative poles $-a$. Define two linear
functionals on such functions by
\[
 \Lambda_H(F)=\sum_{a,j}F_{a,j}H_{a,j},
 \qquad \Lambda_j(F)=\sum_a F_{a,j}.
\]
If $F=E_{a,r}O_{b,s}$, then $F$ is odd and satisfies $F(x)=O(x^{-3})$ as
$x\to\infty$, so that $\Lambda_1(F)=0$. When $p>\max(4m,r+s+1)$, every
coefficient $F_{a,j}$ is $p$-integral. Applying
Lemma~\ref{lem:translation} to each summand $O_{a,j}$ and pairing $t$
with $p-t$ yields
\begin{equation}\label{eq:sample}
 \sum_{t\in I_p^*}F(t)
 =\Lambda_H(F)+
   \sum_{\substack{3\le j\le r+s\\j\ {\rm odd}}}
            K(j)y_{j,p}\Lambda_j(F) \quad\text{in }\mathbb F_p.
\end{equation}
When the row varies over a family of even functions $E$ and the column
over a family of odd functions $O$, each summand $E(t)O(t)$ on the left
of \eqref{eq:sample} defines a matrix of rank at most one over
$\mathbb F_p$.

We conclude this section with the rational shift property of the
series $H_a(t)$ that will drive our corank bounds over $\mathbb Q$.
Given integers $m,u\ge1$ and an even polynomial $V\in\mathbb Q[t]$,
prescribe the Taylor expansion of an even polynomial $A\in\mathbb Q[x]$
at each $-a$ ($1\le a\le m$) by
\[
 A(-a+t)\equiv H_a(t)+V(t)\pmod {t^u}.
\]
By Hermite interpolation at the $2m$ distinct points $\pm1,\ldots,\pm m$,
with the expansions at $+a$ obtained by reflection, such an even
polynomial $A$ exists. At every point
$x_0\in\{-1,\ldots,-(m-1),2,\ldots,m\}$, the polynomial $A$ satisfies
the shift congruence
\begin{equation}\label{eq:shift}
 A(x-1)-A(x)\equiv -\sum_\delta\frac{\epsilon_\delta}{x-\delta}
 \pmod{(x-x_0)^u}.
\end{equation}
Indeed, passing from $H_a$ to $H_{a+1}$ at $-a$ adds the term
$f(a-t)=\sum_\delta\epsilon_\delta/(a-t+\delta)$, while at $+a$ passing
from $a$ to $a-1$ removes $f(a-1+t)$; in both cases the difference
agrees with the rational function on the right of \eqref{eq:shift}.
This rational function cannot be written as $R(x-1)-R(x)$
for any $R\in\mathbb Q(x)$. For any such difference, the residues in
each $\mathbb Z$-orbit sum to zero by telescoping, whereas the four
simple poles $\delta\in\mathcal D$ lie in distinct classes modulo
$\mathbb Z$.
\section{The case of weight three}\label{sec:three}

In weight three, stronger estimates for rational targets varying with
the cutoff $X$ have already been obtained by Tuma
\cite[Theorems~7 and~10]{Tuma} and Ogarko \cite[Theorem~10]{Ogarko}.
We include a short, self-contained proof of the uniform bound needed
for the case $a_5=0$ of Theorem~\ref{thm:A}, matching the $1/24$
baseline of \cite[Proposition~16]{Tuma}.

\begin{lemma}\label{lem:three}
There exists a function $\varepsilon(X)\to0$ as $X\to\infty$ such that
for every $X\ge7$ and every $b=B/d\in\mathbb Q$ in lowest terms with
$d>0$ and $H=\max\{|B|,d\}$ we have
\[
 \frac{\#\{7\le p\le X:p\nmid d,\ B_{p-3}\not\equiv b\pmod p\}}{\pi(X)}
 \ge\frac1{24}-\frac{11}{5}\,\frac{\log H}{X}-\varepsilon(X).
\]
\end{lemma}

\begin{proof}
Let $m$ be a large positive integer, and consider the $2m\times 2m$
rational matrix $M$ with entries
\[
 M_{a r,c s}=(\Lambda_H+10b\Lambda_3)(E_{a,r}O_{c,s}),
 \qquad 1\le a,c\le m,\quad 1\le r,s\le2.
\]

We first show that the corank of $M$ over $\mathbb Q$ is at most eight.
Set $y=x^2$, $G(y)=\prod_{a=1}^m(y-a^2)^2$ and $n=2m$. By comparing
principal parts and dimensions, the row space of even functions and the
column space of odd functions are respectively
\[
 \{R(y)/G(y):\deg R<n\} \qquad\text{and}\qquad
 \{xP(y)/G(y):\deg P<n\}.
\]
Choose an even polynomial $A(x)=A_0(y)$ as in \eqref{eq:shift} with
$u=4$ and $V(t)=10bt^2$. For any $E=R(y)/G(y)$ and $O=xP(y)/G(y)$, the
pairing $(\Lambda_H+10b\Lambda_3)(EO)$ equals half the sum of the
finite residues of $xR(y)P(y)A_0(y)/G(y)^2$, because opposite poles
have equal residues. By the residue theorem, this sum is minus the
residue at infinity, which equals the coefficient of $y^{-1}$ in the
expansion of $R(y)P(y)A_0(y)/G(y)^2$ at $y=\infty$. Testing against
$R(y)=1,y,\ldots,y^{n-1}$ shows that a vector in the right kernel of
$M$ corresponds to a pair of polynomials $P,T\in\mathbb Q[y]$ with
\[
 P(y)A_0(y)\equiv T(y)\pmod {G(y)^2},\qquad \deg P,\deg T<n,
\]
where $T$ is the remainder whose top $n$ coefficients vanish
successively.

If there were more than eight linearly independent relations, we could
form a nontrivial solution with $P\ne0$ in which the four highest
allowed coefficients of both $P$ and $T$ vanish, so that
$\deg P,\deg T<n-4$. Put $P_*(x)=P(x^2)$ and $T_*(x)=T(x^2)$. By
\eqref{eq:shift}, the rational function
\[
 T_*(x-1)P_*(x)-T_*(x)P_*(x-1)
 +P_*(x-1)P_*(x)\sum_\delta\frac{\epsilon_\delta}{x-\delta}
\]
vanishes to order at least four at each of the $2(m-1)$ points
$-1,\ldots,-(m-1),2,\ldots,m$. Clearing the four simple denominators
produces a polynomial of degree at most $4(n-5)+4=4n-16<8(m-1)$, which
must therefore vanish identically. Dividing by $P_*(x-1)P_*(x)$
contradicts the residue obstruction following \eqref{eq:shift} applied
to $T_*/P_*$. Thus $M$ has corank at most eight.

Choose a nonzero minor $\Delta$ of order $k\ge2m-8$ and let
$\widetilde\Delta=d^k\Delta$ be the corresponding minor of $dM$.
Only a common pole can give a term of order three, and there the
product of the two principal parts is a single power. Hence
\[
 \Lambda_3(E_{a,r}O_{c,s})=\mathbf1_{a=c}\mathbf1_{r+s=3}.
\]
All principal coefficients of order $j$ are bounded sums of integer
multiples of inverse powers of nonzero pole differences with exponent
$r+s-j$. Since $H_{a,j}\ll\log(2m)$, the entries of $dM$ are
$O(H\log(2m))$. Hadamard's inequality gives
\[
 \log|\widetilde\Delta|\le 2m\log H+O(m\log(2m)).
\]
By \eqref{eq:H} each entry of $dM$ has valuation at least
$-O(\log(4m)/\log p)$ for $p\le\sqrt{4m}$. These primes contribute
$O(m^{3/2}\log(2m))$ to the logarithm of the denominator of
$\widetilde\Delta$. All implied constants are absolute.

For primes in the range $\sqrt{4m}<p\le 2m$, we have $p^2>4m$, so
multiplying each row indexed by $(a,r)$ by $p^r$ and each column
indexed by $(c,s)$ by $p^s$ makes every entry $p$-integral. The
resulting increase in the $p$-adic valuation of $\widetilde\Delta$ is at most
$2m(1+2)=6m$. For $2m<p\le 4m$, all nonzero pole differences are
$p$-adic units, and only the numbers $H_{a,j}$ with $a>p/4$ can carry a
factor of $p$ in their denominator. It therefore suffices to apply the
same scaling $p^r$ and $p^s$ only to rows and columns with index
greater than $p/4$. Indeed, a pole at such an index has order at most
that of the corresponding factor unless both factors share the pole, in
which case both have been scaled. This costs at most
$6(m-\lfloor p/4\rfloor)$ in the $p$-adic valuation. For all $p>4m$,
every entry of $dM$ is $p$-integral. Combining these ranges with the
prime number theorem shows that the logarithm of the denominator of
$\widetilde\Delta$ is at most
\[
 \left(12+6\int_2^4\left(1-\frac t4\right)\,dt+o(1)\right)m^2
 =(15+o(1))m^2.
\]

If $4m<p\le24m$, $p\nmid d$ and $B_{p-3}\equiv b\pmod p$, then $d$ is a
$p$-adic unit, so \eqref{eq:sample} gives
$\operatorname{rank}_{\mathbb F_p}(dM)\le|I_p^*|=p/12+O(1)$. Row
reduction gives
$v_p(\widetilde\Delta)\ge2m-p/12-O(1)$. By the product formula,
\[
 \sum_{\substack{4m<p\le24m,\ p\nmid d\\B_{p-3}\equiv b\pmod p}}
 \left(2m-\frac p{12}\right)\log p
 \le 15m^2+2m\log H+o(m^2).
\]
The sum over all primes in this interval is
\[
 \left(\int_4^{24}(2-t/12)\,dt+o(1)\right)m^2
 =\left(\frac{50}{3}+o(1)\right)m^2.
\]
The primes dividing $d$ contribute at most $(5m/3)\log d$.
Subtracting and using $2m-p/12\le5m/3$, we find, with
$m=\lfloor X/24\rfloor$, that
\[
 \sum_{\substack{7\le p\le X,\ p\nmid d\\B_{p-3}\not\equiv b\pmod p}}
 \log p\ge \frac X{24}-\frac65\log H-\log d-o(X).
\]
The error is independent of $b$. The sum is at most the count in the
lemma times $\log X$. Since this count is at most $\pi(X)$ and
$\pi(X)\log X/X=1+o(1)$, division by $X$ gives the assertion for all
$X\ge48$ (where $(4m,24m]\subseteq[7,X]$), and we may set
$\varepsilon(X)=1$ for $7\le X<48$.
\end{proof}

If $a_5=0$ and $a_3\ne0$ in Theorem~\ref{thm:A}, take
$b=-3a_0/a_3$. Its height is at most $3H$, and by primitivity the
primes $p\ge7$ dividing its reduced denominator are precisely those
dividing $a_3$. For $p\ge7$ with $p\nmid a_3$, the linear form is
nonzero modulo $p$ precisely when $B_{p-3}\not\equiv b\pmod p$.
Lemma~\ref{lem:three} therefore suffices, since $1/24>0.02811414$ and
$11/5<7.078$, with $(11/5)(\log 3)/X$ absorbed into $\varepsilon(X)$.
If $a_3=a_5=0$, then $a_0=\pm1$, and the form is nonzero at every
prime $p\ge7$.
\section{The estimate in weight five}\label{f:five}

Write $\alpha=n_1/d$, $\beta=n_2/d$ with $n_1,n_2,d\in\mathbb Z$,
$d>0$ and $\gcd(n_1,n_2,d)=1$, and put $H_5=\max\{|n_1|,|n_2|,d\}$.
For $p\ge7$ with $p\nmid d$ we consider the congruence
\begin{equation}\label{f:cong}
 B_{p-5}\equiv\alpha B_{p-3}+\beta\pmod p.
\end{equation}
Let $\chi_p=1$ if $p\ge7$, $p\nmid d$ and \eqref{f:cong} holds, and
$\chi_p=0$ otherwise. We bound a weighted sum of the indicators $\chi_p$
in terms of $\log H_5$, applying the same $\alpha,\beta$ across all
primes and all six scales for a given cutoff $X$.

In weight three it sufficed to estimate the rank at primes exceeding
four times the largest pole index. With two sets of columns we need
smaller primes as well. When $b=p-c$, the poles $-c$ and $b$ coincide
modulo $p$, and the partial fractions at either pole may have
denominators divisible by $p$. We treat these poles together, using
the coordinate $(x+c)/p$.

\subsection{A matrix with two sets of columns}

Applying the translation formula \eqref{eq:sample} to a product of pole
order at most six brings in both $B_{p-3}$ and $B_{p-5}$. Under
\eqref{f:cong}, only $B_{p-3}$ remains free. Placing the coefficient of
$B_{p-3}$ in a second set of columns allows a single column operation
modulo $p$ to restore \eqref{eq:sample} simultaneously on every row,
without letting the residue of $B_{p-3}$ enter the selection of the
rational minor.

Fix $\sigma\in\mathbb Q$ with $2/3\le\sigma\le3/4$. For a positive
integer $\ell$ such that $m=\sigma\ell$ is integral, put
\[
 s_a=1+\mathbf 1_{a\le m},\qquad
 S=\sum_{a=1}^{\ell}s_a=\ell+m,\qquad N=2S.
\]
Index the rows by $E_{a,r}$ for $1\le a\le\ell$ and $1\le r\le 2s_a$.
For each $1\le b\le\ell$ and $1\le s\le s_b$, include two columns
$(O_{b,s},0)$ and $(0,O_{b,s})$. Define the $N\times N$ rational matrix
$M$ through the bilinear form
\begin{equation}\label{f:matrix}
 M(E;g,q)=\Phi(Eg)+\Psi(Eq),\qquad
 \Phi=\Lambda_H+150\beta\Lambda_5,\qquad
 \Psi=\Lambda_3+15\alpha\Lambda_5.
\end{equation}
Under \eqref{f:cong}, the linear combination $\Phi+10B_{p-3}\Psi$
supplies both Bernoulli terms $10B_{p-3}\Lambda_3$ and
$150B_{p-5}\Lambda_5$ modulo $p$. Dropping $s_a$ from $2$ to $1$ for
$a>m$ reduces the denominators produced by pairs with $a+b=p$.

\begin{lemma}\label{f:minor}
For all sufficiently large $\ell$, the matrix $M$ has a nonzero minor
$\Delta$ of order $N-e$ with $0\le e\le24$. If $\rho$ of its rows have
order three or four and $\widetilde\Delta=d^\rho\Delta$, then
\[
 \log|\widetilde\Delta|\le 2\sigma\ell\log H_5+O(\ell\log(2\ell))
\]
with an absolute implied constant.
\end{lemma}

\begin{proof}
Set $y=x^2$ and $G(y)=\prod_{a=1}^{\ell}(y-a^2)^{s_a}$. Comparing
principal parts and dimensions identifies the row space with
$\{R(y)/G(y)^2:\deg R<2S\}$ and each of the two column spaces with
$\{xP(y)/G(y):\deg P<S\}$.

By Hermite interpolation, choose even polynomials $A(x),J(x)$ of degree
strictly less than $6S$ satisfying
\[
 \begin{aligned}
  A(-a+t)&\equiv\sum_{j=1}^{3s_a} H_{a,j}t^{j-1}+150\beta t^4,\\
  J(-a+t)&\equiv t^2+15\alpha t^4
 \end{aligned}
 \qquad\pmod {t^{3s_a}}\qquad (1\le a\le\ell),
\]
with the expansions at $+a$ obtained by reflection. Uniqueness of the
interpolants forces both polynomials to be even. Opposite poles of
$E(Ag+Jq)$ have equal residues, so half the sum of its finite residues
equals \eqref{f:matrix}, which is in turn half the
coefficient of $y^{-1}$ at infinity in $R(AP+JQ)/G^3$. Testing against
$R(y)=1,y,\ldots,y^{2S-1}$ annihilates successively the top $2S$
coefficients of the remainder of $AP+JQ$ modulo $G^3$. The right kernel
of $M$ is therefore isomorphic to the space of triples $(P,Q,T)$ in
$\mathbb Q[y]^3$ satisfying
\begin{equation}\label{f:triple}
 A(x)P(y)+J(x)Q(y)\equiv T(y)\pmod {G(y)^3},
 \qquad \deg P,\deg Q,\deg T<S.
\end{equation}

Suppose for contradiction that the kernel has dimension greater than
$24$. Then we can choose a nonzero triple in which the highest eight
allowed coefficients of $P,Q,T$ vanish. For the remainder of this proof,
view $P,Q,T$ as even polynomials in $x$, each of degree at most $2S-18$.
Define
\[
 D(x)=-\sum_{\delta\in\mathcal D}\frac{\epsilon_\delta}{x-\delta},
 \qquad
 \tau(P,Q,T)=\big(P(x-1),Q(x-1),T(x-1)-D(x)P(x-1)\big).
\]
Whenever both $x$ and $x-1$ lie in $\{\pm1,\ldots,\pm\ell\}$, the local
expansions satisfy $A(x-1)-A(x)=D(x)$ and $J(x-1)=J(x)$ to the smaller
of the two prescribed orders, by \eqref{eq:shift}.

Put $v=(P,Q,T)$. At every point common to the three translates, the row
vectors $v,\tau v,\tau^2v$ satisfy \eqref{f:triple} to the minimum of
the three local orders. Their determinant consequently vanishes with
total multiplicity at least $6S-36$, since on each side of $0$ at most
two points are lost and at most two local orders drop by three across
the transition from $s_a=2$ to $s_a=1$. Only the third column contains
denominators, and clearing $D(x)$ and $D(x-1)$ raises the degree by at
most eight. Because $3(2S-18)+8<6S-36$, the determinant vanishes
identically.

Since $\tau$ is invertible and semilinear over $\mathbb Q(x)$, the
$\mathbb Q(x)$-span of the vectors preceding the first linear
dependence is $\tau$-invariant of dimension at most two. If its
projection onto the first two coordinates has dimension two, then this
span is a graph $T=UP+VQ$ with $U,V\in\mathbb Q(x)$. Invariance under $\tau$
then gives $U(x-1)-U(x)=D(x)$, contradicting the residue obstruction
following \eqref{eq:shift}.

The projection onto the first two coordinates cannot be zero by
\eqref{f:triple}. If it is one-dimensional and $P\ne0$, then $Q/P$ is
periodic and hence constant. Cross-multiplying \eqref{f:triple} and its
translate gives
\[
 T(x-1)P(x)-T(x)P(x-1)-D(x)P(x-1)P(x)=0,
\]
because clearing denominators produces a polynomial of degree at most
$2(2S-18)+4<6S-36$ whose common zeros have total multiplicity at least
$6S-36$. Dividing by $P(x-1)P(x)$ yields the same residue
contradiction. If instead $P=0$, the same argument applied to $Q$ with
$D$ replaced by $0$ shows that $T/Q$ is a constant $c\in\mathbb Q$.
Subtracting $c$ from $J$ leaves order at most two at every interpolation
point, forcing $\deg Q\ge 2\sum_a(3s_a-2)=6S-4\ell$, which contradicts
$\deg Q\le 2S-18$ for large $\ell$.

Since $r\le4$ and $s\le2$, a pole of order five can arise only
from multiplying the two principal parts at a common pole. Their
product has just one term, so
\[
 \Lambda_5(E_{a,r}O_{b,s})=\mathbf1_{a=b}\mathbf1_{r+s=5}.
\]
Thus only the $2m$ rows of orders three and four involve $\alpha,\beta$.
Every principal coefficient is bounded absolutely, and
$H_{a,j}\ll\log(2\ell)$. Multiplying the $\rho$ such rows of the minor
by $d$ gives entries $O(H_5\log(2\ell))$ on those rows and
$O(\log(2\ell))$ elsewhere. Hadamard's inequality and $\rho\le2m$
give the result.
\end{proof}

Fix the row and column sets of this minor. With indeterminates $A_1,A_2$
in place of $\alpha,\beta$, it becomes a polynomial
$\Delta(A_1,A_2)=\sum_{i+j\le\rho}c_{ij}A_1^iA_2^j$ by the same row
count. We prove all unconditional local estimates over the discrete
valuation ring
\[
 R_p=\mathbb Z_p[A_1,A_2]_{(p)},\qquad
 R_p/pR_p=\mathbb F_p(A_1,A_2).
\]
The Gauss valuation of the polynomial is $\min_{i,j}v_p(c_{ij})$.
Every lower bound for it passes to
\[
 \widetilde\Delta=d^\rho\Delta(n_1/d,n_2/d)
   =\sum_{i+j\le\rho}c_{ij}n_1^in_2^jd^{\rho-i-j},
\]
including at primes dividing $d$. When $\chi_p=1$ we also work directly
with the rational parameters over $\mathbb Z_p$, where $d$ is a unit.
In the local arguments write $\mathcal O$ for the ring in use, $\kappa_p$
for its residue field, $v_p$ for its valuation, and $\Delta$ for the
minor over its fraction field. In \eqref{f:matrix} the parameters stand
for $A_1,A_2$ over $R_p$.

For invertible row and column transformations $U,V$ whose entries have
valuations bounded below by an absolute constant, we have
\begin{equation}\label{f:jacobi}
 v_p(\Delta)\ \ge\
 \min_{|I|=|J|=N-e} v_p\big(\det(UMV)_{I,J}\big)
 -v_p(\det U\det V)-O(1).
\end{equation}
Indeed, by Jacobi's complementary minor identity, each $(N-e)\times(N-e)$
minor of $U^{-1}$ equals a signed $e\times e$ minor of $U$ divided by
$\det U$, and similarly for $V$. Applying Cauchy--Binet twice yields
\eqref{f:jacobi}.

\subsection{Local valuations and translation at a pole}\label{f:local}\label{f:poles}

Take $\ell$ large enough that $\sqrt{4\ell}>19$. Write
$u_+=\max(u,0)$. For $p>\sqrt{4\ell}$, set
\[
 I_p^*=\{t\in\mathbb Z:p/4<t<p/3\},\quad n_p=|I_p^*|,\quad
 L=\max(0,\min(\ell,p-\ell-1)),\quad S(L)=\sum_{a=1}^L s_a,
\]
and put $u=(L-\lfloor p/4\rfloor)_+$ and $v=(L-\lfloor p/3\rfloor)_+$.
When $p>\ell$, the indices $1\le a\le L$ are unpaired, while the
remaining indices partition into reflected pairs
\[
 c,\quad b=p-c,\qquad L<c<p/2.
\]
Call an index $a\in\{1,\ldots,\ell\}$ full if $a\le m$ and short
otherwise. A pair $(c,b)$ is called full, mixed, or short according as
it contains two, one, or zero full indices, and a pair with at least
one short index is called a boundary pair. Denote by $m_I$ the number
of full pairs with $c\in I_p^*$, by $m_2$ the number of boundary pairs
with $c>p/3$, and by $m_{ss}$ the number of short pairs. For each mixed
pair, set
\[
 J_c=\{D\in\{3,4\}:c>p/D\},\qquad j_c=|J_c|,\qquad
 \nu_j=3-\sum_{i=1}^{3-j}i\quad (j=0,1,2).
\]
When $p\le\ell$, set these pair counts and sums over pairs equal
to zero. In this range put
\[
 b_p=\#\{c\in\mathbb Z:\ell-p<c<\min(p-m,p/4)\},\qquad
 o_p=\#\{c\in I_p^*:c\ge p-m\},
\]
and $J_p=2b_p+(b_p-o_p)_+$. Put $J_p=0$ for $p>\ell$. Finally, let
$n_{\rm ext}=\#\{t\in I_p^*:t>\ell\}$ and set
\[
 d_p=\begin{cases}
  (\min(\ell,\lfloor p/3\rfloor)-m-n_{\rm ext})_+ & p>2\ell,\\
  0 & p\le2\ell.
 \end{cases}
\]
Define
\begin{align}
 C_p={}&\sum_{L<a\le\ell}(2+8\mathbf 1_{a\le m})
 -J_p
 +\sum_{\substack{a\le L\\a>p/4}}3s_a
 +\sum_{\substack{a\le L\\a>p/3}}(3s_a-2)\notag\\
 &\hspace{14mm}+\sum_{c\ {\rm mixed}} \nu_{j_c}+3m_{ss}+m_I,
 \label{f:cost}\\
 G_p={}&(S(L)-n_p-2v-m_2+m_I)_+.\label{f:localgain}
\end{align}
The sum over mixed pairs uses their smaller members $c$.

\begin{proposition}\label{f:val}
For every prime $p$ in the range $\sqrt{4\ell}<p\le 22\ell$, we have
\[
 v_p(\widetilde\Delta)\ge -C_p+
 \max\{m_{ss}+d_p,\chi_pG_p\}-O(1).
\]
The implied constant is absolute.
\end{proposition}

The first sum in \eqref{f:cost} comes from an initial scaling. The two
sums over unpaired indices come from evaluations at the ends of the
translation intervals. We first describe the scaling and the local
functionals that occur at coincident poles.

By the preliminary scaling at an index $a$, we mean multiplying each row $E_{a,r}$ by $p^r$,
each first column $(O_{a,s},0)$ by $p^s$, and each second column
$(0,O_{a,s})$ by $p^{s-3}$. Its determinant has $p$-adic valuation
\[
 \sum_{r=1}^{2s_a}r+\sum_{s=1}^{s_a}(2s-3)
 =2+8\mathbf 1_{a\le m}.
\]
Between any two preliminarily scaled indices, every entry of $M$ lies
in $\mathcal O$. Indeed, because all nonzero pole differences have
absolute value less than $p^2$, every principal coefficient of order
$j$ in $E_{a,r}O_{b,s}$ has $p$-adic valuation at least $-(r+s-j)$,
while $v_p(H_{a,j})\ge-j$.

Write $H^*_{a,j}$ for the sum defining $H_{a,j}$ with all terms whose
denominators are divisible by $p$ omitted, and let $\Lambda_*$ be the
corresponding regularised functional. For $1\le a<p$,
\begin{equation}\label{f:singular}
 H_{a,j}-H^*_{a,j}=p^{-j}\mathscr B_j(a/p),\qquad
 \mathscr B_j(t)=\sum_{\substack{\delta\in\mathcal D\\ \delta<t}}
               \epsilon_\delta\delta^{-j}.
\end{equation}
To verify this, observe that for $D\in\{3,4\}$, among the integers
$Di-k$ with $1\le i\le a$, $0<k<D$ and $(k,D)=1$, the multiples of $p$
are precisely $hp$ with $0<h<Da/p$ and $(h,D)=1$.

At a pair $c,b=p-c$, introduce the local coordinate $z=(x+c)/p$, so
that the colliding poles $-c$ and $b$ correspond to $z=0$ and $z=1$.
Set $\xi=c/p$ and $e_c=\mathbf 1_{c\in I_p^*}$. On rational functions
of $z$ with poles only at $0,1$ that are bounded at infinity, define
linear functionals $\lambda$ and $\mu_i$ by the table
\begin{equation}\label{f:lambda}
\begin{array}{c|ccc}
 & z^{-j}&(1-z)^{-j}&1\\ \hline
 \lambda& \mathscr B_j(\xi)&-\mathscr B_j(1-\xi)&-e_c\\
 \mu_i&\mathbf 1_{j=i}&-\mathbf 1_{j=i}&0
\end{array}
 \qquad(\mu=\mu_3).
\end{equation}
The dependence of $\lambda$ on $c$ will be left implicit. For an odd
product, the contribution from the two poles $-c,b$ to
$\Lambda_H-\Lambda_*$ equals $\lambda$ evaluated on its local principal
parts (with the constant term omitted), and similarly $p^{-i}\Lambda_i$
on this pair is given by $\mu_i$. The minus signs at $(1-z)^{-j}$ arise
because the coefficient of order $j$ at $b$ is $(-1)^{j+1}$ times that
at $-b$, while $x-b=-p(1-z)$.

We shall also need the regularised translation identity. For a rational function over
$\kappa_p$, let $\operatorname{fp}_t$ denote the constant term in
its Laurent expansion at $t$. The translation identity
\eqref{eq:translate} takes the regularised form
\begin{equation}\label{f:fp}
 H^*_{a,j}+(1-(-1)^j)\sum_{t\in I_p^*}t^{-j}
   \equiv \sum_{t\in I_p^*}\operatorname{fp}_t O_{a,j}\pmod p
       \qquad (1\le a<p).
\end{equation}
Assign the value $0$ to $0^{-j}$ and translate the sums for $t+a$ and
$t-a$ one integer step at a time. Step $i$ changes the first sum by
$(i-\theta_3)^{-j}-(i-\theta_4)^{-j}$, where
$\theta_D=(p\bmod D)/D$, and changes the second (including its sign in
$O_{a,j}$) by $(i-1+\theta_3)^{-j}-(i-1+\theta_4)^{-j}$. Combining the
two gives exactly the summands of $H^*_{a,j}$.

For products with indices less than $p$ and integral principal
coefficients at distinct reduced poles, \eqref{f:fp} applies by
linearity. The order-one
coefficients at the negative poles sum to zero by oddness and decay at
infinity, and by Lemma~\ref{lem:translation} the order-three and
order-five terms supply the Bernoulli corrections in \eqref{f:matrix}
whenever \eqref{f:cong} holds.

For $p>\ell$ we remove the singular terms \eqref{f:singular} at
unpaired indices $a>p/4$. Subtract from $M$ the rank-one forms
\begin{equation}\label{f:outer}
 \epsilon_{1/D}\, E(\eta)g(\eta),\qquad
 \eta=-a+p/D,\quad D\in\{3,4\},\quad p/D<a\le L,
\end{equation}
and denote the remainder by $\mathcal K$. All subsequent row and column
operations are applied simultaneously to $\mathcal K$ and to these $u+v$
subtracted forms. Because $a<p/2$, evaluating the principal part of
$Eg$ at $-a$ in \eqref{f:outer} removes precisely the singular terms
\eqref{f:singular} attached to $a$. On the other hand, the regular part
of an odd product at $-a$ reduces modulo $p$ to minus its finite part
at $a$. The regular parts subtracted in \eqref{f:outer} therefore
cancel from \eqref{f:fp} precisely the terms with $t\le L$ in $I_p^*$.
For $a\in I_p^*$ the sign is $-1$, whereas for $a>p/3$ the contributions
from $D=3$ and $D=4$ have opposite signs and cancel. We shall use the
same cancellation at a mixed pair whenever a product vanishes at the
corresponding point $\eta$.

\subsection{Local identities and small primes}\label{f:identities}

We first give identities for a class with two full indices. They
apply for $0<c<p/2$ and will be used on both sides of $\ell$. Put
\begin{align*}
 h(z)&=\frac{47}{144}\left(\frac1z+\frac1{1-z}\right)
       -\frac1{24}\left(\frac1{z^2}+\frac1{(1-z)^2}\right),\\
 w(z)&=1-h(z)=\frac{\prod_{\delta\in\mathcal D}(z-\delta)}
                         {z^2(1-z)^2},\qquad
 q(z)=\frac5{144z^2(1-z)^2}.
\end{align*}
Because $w$ vanishes at all four points of $\mathcal D$, the local
correction works uniformly on both sides of $c=p/3$. Introduce the
ordered lists
\[
 \mathcal P=(z^{-1},\ldots,z^{-4},(1-z)^{-1},\ldots,(1-z)^{-4}),
 \qquad \mathcal T=(z^{-1},z^{-2},(1-z)^{-1},(1-z)^{-2}).
\]
Let $D_c$ be the $8\times8$ matrix whose row indexed by $P\in\mathcal P$
consists of $(\lambda(PT))_{T\in\mathcal T}$ followed by
$(\mu(PT))_{T\in\mathcal T}$. Set $\omega=(0,0,0,0,1,0,-1,0)$, and let
$\mathbf e_1,\ldots,\mathbf e_8$ denote the standard column basis
vectors of $\mathbb Q^8$.

\begin{lemma}\label{f:ident}
For every $P\in\mathcal P$ we have
\begin{equation}\label{f:zero}
 \lambda(Pw)=\mu(Pq),\qquad
 \lambda(zPw)=\mu(zPq),\qquad
 \lambda(w)=\mu(q)=0.
\end{equation}
In particular, $\lambda(h)=-e_c$, and there exists a vector $v_0$ with
$D_cv_0=(\lambda(P))_{P\in\mathcal P}$ and $\omega v_0=0$.

If $c>p/3$, then the row vector
\[
 \gamma=(-5,13,-7,1,-5,13,-7,1)/19,\qquad
 F=\sum_{i=1}^8\gamma_i\mathcal P_i
\]
satisfies
\begin{equation}\label{f:gamma}
 \gamma D_c=\omega,\qquad
 \lambda(F)=\lambda(zF)=\lambda(z^2F)=\mu_5(Fq)=0,
\end{equation}
and there exists a vector $v_1$ with $D_cv_1=\mathbf e_1-\mathbf e_5$
and $\omega v_1=0$.
\end{lemma}

\begin{proof}
For any function $R$ in the domain of \eqref{f:lambda}, let $R_1$
denote its principal part at $1$. By reflection symmetry of
$\mathcal D$,
\[
 \lambda(R)=-\sum_{\delta\in\mathcal D}\epsilon_\delta R_1(\delta)
          +\sum_{\delta<\xi}\epsilon_\delta R(\delta).
\]
For the three multiples of $w$ appearing in \eqref{f:zero}, the second
sum vanishes identically since $w(\delta)=0$ for all $\delta\in\mathcal D$,
so we may evaluate \eqref{f:zero} as if $\xi<1/4$. Put
$a_j=3^j+(3/2)^j-4^j-(4/3)^j$. When $\xi<1/4$, $\lambda$ takes the
values $0$ and $-a_j$ on $z^{-j}$ and $(1-z)^{-j}$, respectively. The
coordinate vectors of $(h,q)$ and $(zh,zq)$ with respect to the two
copies of $\mathcal T$ are
\[
 v_0=(47,-6,47,-6,10,5,10,5)^{\mathsf t}/144,\qquad
 v' =(-6,0,53,-6,5,0,5,5)^{\mathsf t}/144.
\]
Expanding products by means of
\begin{equation}\label{f:binomial}
 z^{-r}(1-z)^{-s}=
 \sum_{i=1}^r\binom{r+s-i-1}{s-1}z^{-i}
 +\sum_{i=1}^s\binom{r+s-i-1}{r-1}(1-z)^{-i}
\end{equation}
yields, for $\xi<1/4$,
\[
 \begin{aligned}
 D_cv_0&=(0,0,0,0,-a_1,-a_2,-a_3,-a_4)^{\mathsf t},\\
 D_cv'&=(0,0,0,0,-a_1,a_1-a_2,a_2-a_3,a_3-a_4)^{\mathsf t},
 \end{aligned}
\]
which match the vectors $(\lambda(P))_{P\in\mathcal P}$ and
$(\lambda(zP))_{P\in\mathcal P}$. Also $47a_1-6a_2=0$ and
$\mu(q)=0$, proving \eqref{f:zero} and hence $\lambda(h)=-e_c$ as well
as the stated properties of $v_0$.

Now suppose $c>p/3$, so that $\mathscr B_j(\xi)=\mathscr B_j(1-\xi)=3^j-4^j$. Reflection
$z\mapsto 1-z$ negates $\lambda$ and $\mu_i$ while fixing $F$ and $q$.
Using \eqref{f:binomial}, one checks directly that $19F$ pairs with
$z^{-1},z^{-2}$ to $0,0$ under $\lambda$ and to $19,0$ under $\mu$,
giving $\gamma D_c=\omega$. Symmetry under $z\mapsto 1-z$ forces
$\lambda(F)=\mu_5(Fq)=0$ and $F(z)=O(z^{-2})$ as $z\to\infty$. From
\eqref{f:zero} we get $\lambda(zF)=\omega v'=0$, and reflection then
gives $\lambda(z^2F)=0$ as well. Finally, take
\[
 v_1=(-2155,606,-2155,606,11230,16775,11230,16775)^{\mathsf t}/13680.
\]
On any symmetric input $(u,v,u,v,s,t,s,t)^{\mathsf t}$, the first four
coordinates of $D_c$ act on $(u,v,s,t)^{\mathsf t}$ by the matrix
\[
 \begin{pmatrix}
 -7&-30&0&1\\-44&-175&1&0\\-219&-825&1&1\\-1000&-3630&1&2
 \end{pmatrix},
\]
and the last four coordinates are their negatives. Direct
multiplication verifies $D_cv_1=\mathbf e_1-\mathbf e_5$ and
$\omega v_1=0$.
\end{proof}

We now prove Proposition~\ref{f:val} for $p\le\ell$, working over
$\mathcal O=R_p$. Apply the preliminary
scaling at every index, at a cost of $2\ell+8m$. If $b_p=0$ this
suffices. Otherwise $2p>\ell+m$, so $p>5\ell/6$ and $p>m$. Group the
indices by their residue up to sign, represented by $0\le c<p/2$.
The class of zero consists only of $p$. We may expand along its rows
and columns first, since all entries are integral and the number of
additional omissions is bounded. In \eqref{f:jacobi} this merely
increases $e$ by a bounded amount.

In a nonzero class the indices $c,p-c$ are always present. A third
index $p+c$ occurs for $c\le\ell-p$, in which case
$c<p/4$ and $p-c\ge2p-\ell>m$. We use the powers $(z-k)^{-j}$ at
$k=0,1,-1$, respectively. At $p-c$ this amounts to multiplying rows
by $(-1)^r$ and columns by $(-1)^{s+1}$. Write $s_k'$ for the largest
column order at each site.
In increasing order of $k$, the possible lists of orders are
$(1,2,1)$, $(2,1)$ and $(2,2)$. A mixed pair has
$c<p-m\le p/3$. Call it selected if $c<p/4$. There are $b_p$ selected
pairs and $o_p$ full pairs with $p/4<c<p/3$.

For a row principal part $P$ and column principal parts $(T,Q)$, the
local functions are obtained by even reflection of $P$ and odd
reflection of $T,Q$, with a further factor $p^{-3}$ on $Q$. Thus the
row is $P(z)+P(2c/p-z)$, and the first column is $T(z)-T(2c/p-z)$.
Extend \eqref{f:lambda} by
\[
 \lambda((z+1)^{-j})=\sum_{\delta\in\mathcal D}\epsilon_\delta\delta^{-j},
 \qquad \mu_i((z+1)^{-j})=\mathbf1_{j=i}.
\]
Indeed, for $p+c$ the multiples counted in \eqref{f:singular} include
all four fractions and no others, since $\xi=c/p<1/4$ there.
Modulo $p$ the matrix splits into blocks
\[
 (P;T,Q)\longmapsto\lambda(PT)+\mu(PQ).
\]
A local principal coefficient of order $j$ carries $p^j$ in the
variable $x$, so the fifth-order terms carry $p^5$ and $p^2$,
respectively. Between distinct classes the first block has at least
one spare power of $p$, and a third-order pole in the second block
requires $r\ge3$, whence $r+s-3\ge1$.

At each selected pair replace the fourth row and the last column of
the second block by the reflected functions with principal parts
\[
 \begin{gathered}
 F_0=z^{-3}-z^{-4},\qquad
 h_0=-197z^{-1}+150z^{-2}-6(z-1)^{-1},\\
 q_0=\frac5{z^2(z-1)}=-5z^{-1}-5z^{-2}+5(z-1)^{-1}.
 \end{gathered}
\]
The pivot coefficients $-1,5$ are units. The row and column are left
and right null vectors of the local block. Indeed, $F_0/(z-1)=z^{-4}$, and
$F_0$ times any column power has poles only at zero, of orders at
least four. On the row powers $z^{-1},\ldots,z^{-4},(z-1)^{-1},
(z-1)^{-2}$, substitution in \eqref{f:binomial} gives
\[
 (\lambda(Ph_0))_P=-(\mu(Pq_0))_P=(5,5,5,5,0,-5)^{\mathsf t}.
\]

We need the entries of these rows and columns to higher precision.
For a proper local function with integral principal coefficients and
order of decay at least $j$ at infinity, the Taylor coefficient of
degree $i$ at another class lies in $p^{j+i}R_p$.
Indeed, the arguments are $(a-c)/p+z$ and $(a+c)/p-z$, with
$p\nmid(a-c)(a+c)$, so we may expand in inverse powers. The same estimate holds for the
reflected term at its own class and after an integral translation of
the local coordinate.

Every new row is divisible by $p^3$ on the first columns. Away from
its class this follows from $F_0=O(z^{-3})$. In its own class the
singular part vanishes on powers of $z^{-1}$. For $\Lambda_*$ a pole
of order $j<3$ in the product of $F_0$ with a regular term requires
Taylor degree at least $3-j$, supplying the missing powers of $p$.
The reflected part of the row is already divisible by $p^3$.

Write $T_1(Q)=[z^{-1}]_\infty Q$. On a second column from class $a$,
only the constant term of its regular part at the row class $c$ can
contribute modulo $p^2$. Since $[z^{-3}]F_0=1$, the entry is
\[
 pK_{ca}T_1(Q)\pmod {p^2},\qquad
 K_{ca}=\begin{cases}
 -1/(2c)&a=c,\\
 (a-c)^{-1}-(a+c)^{-1}&a\ne c .
 \end{cases}
\]
At the intersection of any new row and any new column the entry is
divisible by $p^3$. Both $F_0$ and $q_0$ decay to order three, and
at a common class $F_0q_0=5z^{-6}$ has neither a third nor a fifth
coefficient. We can thus divide all the new rows and columns by $p$,
saving $2b_p$ powers of $p$, with all their intersections still zero
modulo $p$.

On the unchanged rows of any one class, each divided column reduces
to a linear combination of
\[
 (\lambda(P))_P,\qquad (\mathbf1_{\operatorname{ord}P=1})_P.
\]
Indeed, before division and modulo $p^2$, the regular part of $h_0$
at the row class is a constant multiple of $p$, giving the first
vector, and that of $q_0$ vanishes. At the column class the regular
part of a row contributes only for simple powers, whose leading
distant coefficients are independent of the shift $k$. This gives
the second vector. At a common class the principal parts cancel by
the right null relation. The only possible terms from $\Lambda_*$
are then the simple coefficients of $Ph_0$ multiplied by $pH^*_{c,1}$
or $pH^*_{p-c,1}$. Since $H^*_{p-c,1}\equiv H^*_{c,1}\pmod p$ by
\eqref{f:fp}, these two multipliers agree modulo $p^2$, while the
coefficients sum to zero because $Ph_0=O(z^{-2})$.

Except at full pairs in the middle interval, we can represent $T_1$
on the old second columns by unchanged rows annihilating both vectors. Put
\[
 \mathcal D_\xi=\{\delta\in\mathcal D:\delta<\xi\},\qquad
 d_c=\sum_{k\ne0}s'_k+|\mathcal D_\xi|,\qquad
 P_c(z)=\frac{\prod_{k\ne0}(z-k)^{s'_k}
                  \prod_{\delta\in\mathcal D_\xi}(z-\delta)}{z^{2+d_c}}.
\]
Here $k$ runs over the sites present. We have $d_c=2$ for a triple
or a full pair with $\xi<1/4$, and $d_c=1$ or $2$ for a mixed pair
according as $\xi<1/4$ or $\xi>1/4$. Thus in all four cases $P_c$ is
an allowed row, using only orders two and three at a selected pair. For each column power $T$, the product $P_cT$ has no
pole outside zero and vanishes at every $\delta\in\mathcal D_\xi$.
Since $P_c=z^{-2}+O(z^{-3})$ at infinity, it follows that
\[
 \lambda(P_cT)=0,\qquad \mu(P_cT)=T_1(T),\qquad
 \lambda(P_c)=T_1(P_c)=0.
\]
For a full pair with $\xi>1/3$, the function $F$ of Lemma~\ref{f:ident}
(expressed in the local basis $(z-1)^{-j}=(-1)^j(1-z)^{-j}$ at $k=1$)
has the same properties, since $\omega$ represents $T_1$ in the basis
$\mathcal T$ and $\lambda(F)=T_1(F)=0$.

Subtracting $K_{ca}$ times these combinations in class $a$ from the
divided row in class $c$ leaves only the $T_1$ directions of the
$o_p$ full pairs in the middle interval. The $b_p$ divided rows thus
have rank at most $o_p$ modulo $p$. Row reduction gives a further
saving of $(b_p-o_p)_+$, up to a bounded loss for the omitted rows
and columns by \eqref{f:jacobi}. This proves the estimate with $J_p$.

\subsection{Changes of basis and the rows outside full pairs}\label{f:changes}\label{f:other}

For the rest of the local proof suppose that $p>\ell$. Every full pair then has
$c=p-b\ge p-m>p/4$. Rows and columns at unpaired indices
are initially left untouched. At the larger member $b$ of every pair,
negate both sets of columns so that in local coordinates the principal
parts of $p^sO_{c,s}$ and $-p^sO_{b,s}$ are $z^{-s}$ and $(1-z)^{-s}$,
respectively.

At each full pair, scale the rows and the first and second sets of
columns by
\begin{equation}\label{f:full}
 p^{r-2},\qquad p^{s+2},\qquad p^{s-1},
\end{equation}
respectively. The total determinant exponent agrees with that of the
preliminary scaling. The corresponding $8\times8$ diagonal block of $\mathcal K$
is $p$-integral and reduces modulo $p$ to $D_c$. The combined exponents
are $r+s$ in the first column set (leaving only the singular terms of
\eqref{f:singular}) and $r+s-3$ in the second (so $\Lambda_5$ carries
two extra powers of $p$), while the evaluation points in \eqref{f:outer}
remain separated from the pair modulo $p$. Between two distinct full
pairs, every entry vanishes modulo $p$, since at each pole the order of
the product is at most that of the factor located there (in particular,
a third-order coefficient in the second column set requires $r\ge3$).

At a boundary pair, apply the preliminary scaling except on the
following rows and second columns. At a mixed pair, keep the scaled
rows at $c$ of orders $1,\ldots,1+j_c$ and replace the remaining
$3-j_c$ rows at $c$ by
\begin{equation}\label{f:rows}
 R_{c,i}(x)=
 \frac{(x^2-b^2)\prod_{D\in J_c}(x^2-(c-p/D)^2)}
      {(x^2-c^2)^{i+1+j_c}},\qquad 1\le i\le3-j_c.
\end{equation}
Since $2c$ is a $p$-adic unit, expanding $R_{c,i}$ at $-c$ expresses it
in the basis $E_{c,r}$ with $p$-integral coefficients whose leading
coefficient has valuation $1+j_c$ (each numerator factor contributing
one power of $p$). This triangular change of rows therefore lowers the
determinant exponent by $\sum_{i=1}^{3-j_c}i$. For the second columns
at a mixed pair and at a short pair, take (up to signs)
\begin{equation}\label{f:divided}
 \begin{aligned}
 &O_{c,1},\quad O_{c,2},\quad
     p^{-2}(O_{b,1}-O_{c,1}-pO_{c,2}),\\
 &O_{c,1},\quad p^{-1}(O_{b,1}-O_{c,1}),
 \end{aligned}
\end{equation}
respectively. Both lists consist of $p$-integral combinations of the
preliminarily scaled columns and raise the determinant exponent by
three. Because the final column on each line equals $f(x)-f(-x)$ for
$f(x)=1/((x+c)^2(x+c-p))$ and $f(x)=1/((x+c)(x+c-p))$, respectively,
its Laurent expansions away from the pair are $p$-integral. At the same mixed pair,
the factor $x^2-b^2$ in \eqref{f:rows} cancels the nearby poles at
$\pm b$ exactly.

It remains to adjust the unpaired first columns. For any proper
rational function $T(z)$ with poles only at $0,1$, define the odd
function
\[
 [T]_c(x)=T((x+c)/p)-T((c-x)/p),
\]
which has the prescribed local principal parts at $-c,b$. Given an
unpaired first column $g=O_{a,s}$, set
\begin{align*}
 h_A(z)&=\frac2z-\frac1{z^2},\qquad
 h_I(z)=\frac29\left(\frac1z+\frac1{1-z}\right),\\
 \widetilde g&=g-\sum_{\substack{c\ {\rm mixed}\\ j_c=0}}g(-c)[h_A]_c,
 \qquad T_c(z)=\widetilde g(-c)+pz\widetilde g'(-c)
                       \quad(c\ \text{full pair}),\\
 H_g&=\sum_{c\ {\rm full}}[T_ch]_c+
             \sum_{\substack{c\ {\rm mixed}\\j_c=1}}g(-c)[h_I]_c,\qquad
 Q_g=\sum_{c\ {\rm full}}[T_cq]_c,
\end{align*}
and replace $(g,0)$ by
\begin{equation}\label{f:g}
 (\widetilde g-H_g,-p^{-3}Q_g).
\end{equation}
Because these are additions of paired columns to unpaired columns, the
transformation has determinant one. Note that $1-h_A(z)=(1-1/z)^2$ has
a double zero at $z=1$, and that at a mixed pair with $j_c=1$ we have
$\lambda(h_I)=-1$, since $\lambda$ evaluates to $-4$ and $-1/2$ on
$z^{-1}$ and $(1-z)^{-1}$.

In what follows, $O(p^k)$ denotes divisibility by $p^k$ in $\mathcal O$,
understood coefficient by coefficient for local Taylor or Laurent
expansions. Away from their own pairs, the summands of
$\widetilde g-g$, $H_g$, and $Q_g$ are $O(p)$, $O(p^2)$, and $O(p^4)$,
respectively, by the orders at infinity of $h_A,h_I,h,q$ and the factor
$p$ multiplying $z$ in $T_c$. In particular, $T_c$ has $p$-integral
coefficients. At a full pair (including the regular contribution of the
reflected poles),
\begin{equation}\label{f:locg}
 H_g=T_ch+O(p^2),\qquad Q_g=T_cq+O(p^4),
\end{equation}
and a distant term that is $O(p^k)$ as a function of $x$ reduces to a
constant modulo $p^{k+1}$ in the local coordinate $z=(x+c)/p$.

We now verify $p$-integrality and compute the reductions modulo $p$ of
all entries of $\mathcal K$ on rows outside the full pairs.

Consider first an unpaired row or a row $R_{c,i}$ from \eqref{f:rows}.
As a rational function over $\kappa_p$, $R_{c,i}$ reduces to
$(x^2-c^2)^{-i}$. Because $R_{c,i}$ vanishes at $-c+p/D$ for every
$D\in J_c$, we may subtract \eqref{f:outer} at these points as well
with zero net effect on every product regular there. The singular
contribution at $-c$ then equals minus the signed regular parts
evaluated at those points. When $R_{c,i}$ is paired with a column at
$b$, the simple pole at $b$ cancels, leaving $p$-integral principal
coefficients, and the same applies to the divided column in
\eqref{f:divided}.

On either kind of row, every paired column is $p$-integral in $\mathcal K$. For
first columns at separated pairs, the factor $p^s$ covers the singular
terms at the column poles, and the extra $p^2$ in \eqref{f:full} forces
all full first columns to vanish modulo $p$. For second columns, use
\eqref{f:divided} together with the observation that at a separated
column pole of order at most two there is no order-three or order-five
principal coefficient. Among the full second columns, only the simple
ones survive modulo $p$. Since $O_{b,1}\equiv O_{c,1}\pmod p$ and we
negated columns at $b$, their two entries at each full pair are
opposite. Thus every such row restricts on each full block to a
multiple of $\omega$ modulo $p$.

Consider next the unpaired columns on these rows. The unpaired second
columns are $p$-integral. In \eqref{f:g}, the component $-p^{-3}Q_g$
contributes zero modulo $p$ by \eqref{f:locg} and the $O(p^4)$ bound at
the row poles. Replacing $g$ by $\widetilde g$ leaves the entry
unchanged modulo $p$, because the added terms carry a factor of $p$ at
their own poles (which have no singular endpoint since $j_c=0$) and
yield regular parts divisible by $p$ elsewhere. This includes a shared
pole of $h_A$ and $R_{c,i}$, where again $j_c=0$.

After the subtractions \eqref{f:outer}, the contribution at a full pair
separated from the row $E$ to the term involving $EH_g$ is, modulo $p$,
\[
 E(-c)g(-c)\lambda(h)=-e_cE(-c)g(-c)=e_cE(c)g(c).
\]
Indeed, every local principal coefficient of order $j$ carries $p^j$ in
the original variable $x$, so all regularised terms vanish modulo $p$,
while at the row poles the corresponding summand of $H_g$ has Taylor
coefficients divisible by $p^2$. The same evaluation holds for the
contribution of $h_I$ at a separated mixed pair in $I_p^*$. If that
mixed pair belongs to the row $R_{c,i}$ itself, the pole at $b$ in
$[h_I]_c$ cancels. Since $[h_I]_c$ is a $p$-integral linear combination
of $pO_{c,1}$ and $pO_{b,1}$, both the principal coefficients of
$R_{c,i}[h_I]_c$ and its regular part at $-c$ are divisible by $p$,
while its value at $-c+p/4$ vanishes. For $R_{c,i}g$, the subtraction
at $-c+p/4$ already removes the finite part at $c$ in \eqref{f:fp}, and
when $j_c=2$ the two regular parts cancel modulo $p$.

This proves $p$-integrality of these entries without assuming
\eqref{f:cong}. When \eqref{f:cong} holds, adding $10B_{p-3}$ times
the corresponding unpaired second column to each column \eqref{f:g} in
the reduced remainder gives, by \eqref{f:fp}, the entry
\begin{equation}\label{f:external}
 \sum_{\substack{t\in I_p^*\\t>\ell}}E(t)g(t) \pmod p
\end{equation}
on every unpaired row and every row $R_{c,i}$.

The remaining rows outside the full pairs are the preliminarily scaled
boundary rows. Their entries on paired columns are $p$-integral by the
preliminary scaling and \eqref{f:divided}, and vanish modulo $p$ on all
full columns and all unpaired second columns by pole separation. On a
column \eqref{f:g}, only the singular terms at their own pair can
survive modulo $p$, giving
\[
 g(-c)\lambda\big(P(1-h_*)\big),\qquad
 h_*=\begin{cases}
 h_A & c<p/4,\\
 h_I & p/4<c<p/3,\\
 0 & c>p/3,
 \end{cases}
\]
where $P=z^{-r}$ or $(1-z)^{-r}$ according to the row. Indeed, each
principal coefficient of order $j$ at the pair carries $p^j$, each
scaled row carries $p^r$ at every other index, and the $Q_g$ term
contributes zero modulo $p$. When $c<p/4$, the double zero of $1-h_A$
at $1$ kills both rows at $b$, and $\lambda$ vanishes on powers of
$z^{-1}$. Consequently, on the unpaired columns these rows contribute
rank at most one per boundary pair with $c>p/4$.

\subsection{Full pairs and the remaining denominators}\label{f:fullrows}

We now turn to the rows \eqref{f:full} at full pairs. The linear Taylor
polynomial $T_c$ in \eqref{f:g} was chosen precisely so that two powers
of $p$ cancel here for $p$-integrality, and a third power cancels for
the combination $\gamma$ when $c>p/3$, enabling us to eliminate the
direction $\omega$.

\begin{lemma}\label{f:paired}
The entries of $\mathcal K$ on the full-pair rows \eqref{f:full} and all
unpaired columns are $p$-integral. If $c>p/3$, then the linear
combination $\gamma$ of the eight rows of the full pair $(c,b)$
vanishes modulo $p$ on all unpaired columns.
\end{lemma}

\begin{proof}
On unpaired second columns both claims follow immediately from
separation of poles. A third-order principal coefficient requires
$r\ge3$, so the factor $p^{r-2}$ makes it divisible by $p$, and no
fifth-order coefficient can arise.

For a column \eqref{f:g}, take a row $R=p^rE_{a,r}$ at a full pair
before dividing by $p^2$. At any full pair $(c,b)$, write
\[
 R=P(z)+p\kappa_c+O(p^2),\qquad
 P(z)=\begin{cases}
 z^{-r} & a=c,\\
 (1-z)^{-r} & a=b,\\
 0 & \text{otherwise},
 \end{cases}
\]
where $\kappa_c\in\mathbb Z_p$ and $\kappa_c=0$ for $r\ge2$. We
separate the regularised functional $\Lambda_*$ (with the regular parts
of \eqref{f:outer} removed) from the singular terms at paired indices.

\emph{The regularised terms modulo $p^2$.}
For $Rg$, the regularised contribution is
\begin{equation}\label{f:regular}
 p^r\sum_{\substack{t\in I_p^*\\t>L}}
              \operatorname{fp}_t(E_{a,r}g)\pmod {p^2},
\end{equation}
where each finite part in $\mathbb F_p$ may be lifted arbitrarily to
$\mathbb Z_p$. For $r\ge2$ both sides vanish modulo $p^2$ by pole
separation. For $r=1$ both factors have pole order at most two at their
respective poles, so \eqref{f:fp} and \eqref{f:outer} give
\eqref{f:regular}. Since $p>\ell$ and a full pair exists, every $t>L$ in
$I_p^*$ is the smaller member of a pair.

The corrections built from $h_A$ and $h_I$ do not alter
\eqref{f:regular}. At a mixed pair their principal coefficients carry
a factor of $p$ while $R$ carries another, and at the full pair the
correction to $g$ is $O(p)$. For a summand $[T_ch]_c$ of $H_g$, each
principal coefficient of order $j$ in the product with $R$ at that pair
is divisible by $p^j$, so only simple coefficients can matter modulo
$p^2$. After dividing by $p$, they reduce to the residues at $0$ and
$1$ of $P(z)g(-c)h(z)$, which sum to zero by the order at infinity,
while their multipliers agree modulo $p$ since
$H^*_{b,1}\equiv H^*_{c,1}\pmod p$ by \eqref{f:fp}. All other terms
(including the evaluations \eqref{f:outer}) vanish modulo $p^2$ by
separation, and $150\beta\Lambda_5$ vanishes modulo $p^2$ because an
order-five coefficient can occur only at a shared pair and carries
$p^5$.

\emph{The singular terms modulo $p^2$.}
At any full pair, the combined contribution of the singular terms and
$-p^{-3}\Psi(RQ_g)$ is obtained by applying $\lambda$ and $-\mu$ to the
principal parts of
\begin{equation}\label{f:two}
 (P+p\kappa_c)T_cw \qquad\text{and}\qquad (P+p\kappa_c)T_cq,
\end{equation}
respectively, using \eqref{f:locg} and the fact that $p^{-3}\Lambda_5$
still carries two powers of $p$. Drop terms of order $O(p^2)$ before removing
polynomial parts. With the constant terms included, the sum vanishes by
\eqref{f:zero}. The polynomial part of the first expression in
\eqref{f:two} is the constant
\[
 p\kappa_c\widetilde g(-c)+p\widetilde g'(-c)[z^{-1}]_\infty P
 \equiv p^r\operatorname{fp}_{-c}(E_{a,r}g)\pmod {p^2},
\]
where $[z^{-1}]_\infty P$ denotes the coefficient of $z^{-1}$ at
infinity (for $r=1$ it equals $1,-1$, or $0$ according as $a=c$, $a=b$,
or neither, matching the residue of the reduced row at $-c$, while for
$r\ge2$ both sides vanish). Subtracting this constant adds
$e_cp^r\operatorname{fp}_{-c}(E_{a,r}g)$ by \eqref{f:lambda}.

At a mixed pair in $I_p^*$, $R$ is regular and constant modulo $p^2$ in
$z$ with value $R(-c)$, so the correction $-g(-c)[h_I]_c$ contributes
$R(-c)g(-c)$ via $\lambda(h_I)=-1$. No other pair contributes. By
oddness, summing these contributions over all pairs cancels
\eqref{f:regular}, proving $p$-integrality after dividing by $p^2$.

\emph{The additional power at $c>p/3$.}
Fix a full pair $(c,b)$ with $c>p/3$, and put
\[
 R=F((x+c)/p)+F((c-x)/p),\qquad A=[z^{-2}]_\infty F,
\]
so that $p^{-2}R$ is the row combination $\gamma$ of the eight rows
\eqref{f:full}. Because $F(z)=O(z^{-2})$ at infinity, we have
\begin{equation}\label{f:merged}
 p^{-2}R\equiv A E_{c,2}\pmod p
\end{equation}
as rational functions, and likewise for Taylor expansions away from
$\pm c$. We evaluate the entry before division modulo $p^3$.

We first note that for every pair $c',b'=p-c'$,
\begin{equation}\label{f:reflection}
 H^*_{b',1}\equiv H^*_{c',1}+pH^*_{c',2}\pmod {p^2},
 \qquad H^*_{b',2}\equiv-H^*_{c',2}\pmod p.
\end{equation}
For $1\le i\le p$, put $f_j(i)=H^*_{i,j}-H^*_{i-1,j}$ (with
$H^*_{0,j}=0$). Reflection gives
$f_1(p+1-i)\equiv -f_1(i)-pf_2(i)\pmod{p^2}$ and
$f_2(p+1-i)\equiv f_2(i)\pmod p$. The complete inverse-square sum
yields $\sum_{i=1}^p f_2(i)\equiv0\pmod p$, so summing the first
congruence gives $\sum_{i=1}^p f_1(i)\equiv0\pmod{p^2}$. Deleting the
last $c'$ terms yields \eqref{f:reflection}.

Apply \eqref{f:reflection} to $R(\widetilde g-H_g)$ at each pair
$(c',b')$. Set $Z=x+c'$, and denote the principal coefficients of order
one and two at $Z=0$ and $Z=p$ by $a_1,a_2$ and $b_1,b_2$, with respect
to $Z^{-1}$ and $(Z-p)^{-1}$. Each coefficient of order $j$ is
divisible by $p^j$, and by oddness the order-two coefficient at the
positive pole enters with a minus sign. Hence \eqref{f:reflection}
gives the contribution to $\Lambda_*$ modulo $p^3$ as
\[
 (a_1+b_1)H^*_{c',1}+(a_2+b_2+pb_1)H^*_{c',2}.
\]
Expanding $(Z-p)^{-1}$ in powers of $p$ over the ring of rational
functions integral for the Gauss valuation, we find that the principal
part at the reduced pole $Z=0$ is $(a_1+b_1)/Z$ modulo $p^2$, since order-two and
higher coefficients are divisible by $p^2$. On the other hand,
\eqref{f:merged} implies that the entire product is divisible by $p^2$,
as are all unpaired principal parts. Uniqueness of partial fractions at
distinct reduced poles, first modulo $p$ and then after dividing by
$p$, forces $p^2\mid a_1+b_1$. Modulo $p^3$ the principal part is
$(a_1+b_1)/Z+(a_2+b_2+pb_1)/Z^2$. Dividing by $p^2$
thus recovers the regularised functional applied to the partial
fractions of $AE_{c,2}g$ modulo $p$. The regular parts in
\eqref{f:outer} reduce identically by \eqref{f:merged}. Because
$c\notin I_p^*$ and the two factors have distinct poles of order at
most two, the total regularised contribution is
\begin{equation}\label{f:third}
 p^2\sum_{\substack{t\in I_p^*\\t>L}}A E_{c,2}(t)g(t)\pmod {p^3},
\end{equation}
while $\Lambda_5$ in the first column set again vanishes modulo $p^3$.

At the distinguished pair $(c,b)$, working modulo $p^3$ gives
\[
 \begin{aligned}
 R&\equiv F+p^2B,\\
 \widetilde g-H_g&\equiv T_cw+p^2(B'+B''z^2),\\
 Q_g&\equiv T_cq
 \end{aligned}
\]
for $p$-integral constants $B,B',B''$, using the Taylor expansion of
$\widetilde g$ through degree two and the fact that distant terms of
$H_g$ are constant to this precision. The terms involving $FT_c$ and
$p^2BT_c$ cancel by \eqref{f:zero}, while the terms involving $B',B''$
and the second-column term $-15\alpha p^2\mu_5(Fg(-c)q)$ all vanish by
\eqref{f:gamma}. Constant terms make no contribution because $e_c=0$.

At every other pair $(c',b')$, the row $R$ is constant modulo $p^3$ with
value $p^2AE_{c,2}(-c')$. By the same calculation as in \eqref{f:two}
(or via $\lambda(h_I)=-1$ for a mixed pair in $I_p^*$), the pair
contributes $p^2e_{c'}AE_{c,2}(-c')g(-c')$. Summing over all pairs cancels
\eqref{f:third}, completing the proof.
\end{proof}

The only entries of $\mathcal K$ not yet shown to be $p$-integral are those
pairing the full-pair rows \eqref{f:full} against a first column
$G=\pm p^sO_{a,s}$ belonging to a boundary pair. On the eight rows of a
full pair $(c,b)$, these entries have $p$-adic valuation at least $-1$,
and after multiplying by $p$ their reduction modulo $p$ lies in
\begin{equation}\label{f:span}
 \operatorname{span}_{\kappa_p}
 \big\{(\lambda(P))_{P\in\mathcal P},\ \mathbf e_1-\mathbf e_5\big\}.
\end{equation}
To see this, consider $p^rE$ before dividing by $p^2$ and work modulo
$p^2$. The regularised terms and subtracted evaluations are divisible
by $p^{r+s}$. At the full pair, the singular term reduces to
$G(-c)\lambda(P)$ because $G(-c)\in p\mathbb Z_p$ and the variation of
$G$ is divisible by $p^2$. At the boundary pair, only $r=1$ can
contribute modulo $p^2$, and the two order-one rows have opposite
reductions there before scaling since $E_{b,1}\equiv -E_{c,1}\pmod p$.
This yields \eqref{f:span}.

We now eliminate these denominators using the full columns \eqref{f:full}
divided by $p$. For each full pair $(c,b)$, add multiples of the full
columns divided by $p$ to the boundary first columns to remove the
vector $(\lambda(P))_{P\in\mathcal P}$ via $v_0$ of Lemma~\ref{f:ident},
and when $c>p/3$ remove $\mathbf e_1-\mathbf e_5$ as well via $v_1$.
Because distinct full blocks vanish against one another modulo $p$, and
because on all non-full rows the full columns reduce to multiples of
$\omega$ while $\omega v_0=\omega v_1=0$, all of these column additions can
be carried out simultaneously without disturbing $p$-integrality
elsewhere. Finally, for each of the $m_I$ full pairs with $c\in I_p^*$,
replace row five by the sum of rows one and five and multiply row one
by $p$. This clears the remaining denominator along
$\mathbf e_1-\mathbf e_5$ at a cost of one power of $p$ per pair, so
the transformed remainder $\mathcal K$ is $p$-integral. On removal of the
boundary columns, the first row at each such pair is zero modulo $p$.
All entries on the remaining columns were integral before the
multiplication by $p$.

\subsection{Rank bounds and proof of Proposition~\ref{f:val}}\label{f:rankval}

Suppose first that $\chi_p=1$. We estimate
$\operatorname{rank}_{\mathbb F_p}\mathcal K$. Discard all boundary columns at
the cost of their number. For each full pair with $c>p/3$, use the row
combination $\gamma$ of Lemma~\ref{f:paired} to eliminate the multiples
of $\omega$ in the rows outside the full pairs. By \eqref{f:gamma}
and Lemma~\ref{f:paired}, this leaves all other full blocks and all
unpaired columns unchanged modulo $p$. The number of boundary columns
and full-pair rows together is $N-2S(L)$. By the preceding observation we
can omit $m_I$ zero rows. The restrictions of the non-full rows to
the full columns now have rank at most $m_I$, one direction $\omega$
per full pair with $c\in I_p^*$.

On the remaining unpaired columns, the second set contributes rank at
most $S(L)$. Let $m_1$ count the boundary pairs with $c\in I_p^*$. By \eqref{f:external}, the
unpaired first columns contribute rank at most $n_{\rm ext}$ on the
unpaired rows and the rows \eqref{f:rows}, and by \S\ref{f:other} at
most $m_1+m_2$ on the remaining boundary rows. Combining these bounds
gives
\[
 \operatorname{rank}_{\mathbb F_p}\mathcal K
 \le N-S(L)+n_{\rm ext}+m_1+m_2
 =N-S(L)+n_p-u+v+m_2-m_I,
\]
where the equality comes from partitioning $I_p^*$ into its $u-v$
unpaired indices, the $m_I+m_1$ smaller members of pairs in $I_p^*$, and
the $n_{\rm ext}$ indices exceeding $\ell$.

For either choice of $\mathcal O$, expand by multilinearity a minor
of order $N-e$ of the sum of $\mathcal K$ and the $u+v$ forms
\eqref{f:outer}. Each rank-one form
can occur at most once in a given term, leaving a minor of $\mathcal K$ of order
at least $N-e-u-v$. By $p$-integral row reduction, that minor of $\mathcal K$
has $p$-adic valuation at least $(G_p-e)_+$ under \eqref{f:cong}, and
at least $0$ unconditionally.

Next we bound the negative valuations contributed by the determinants
of the evaluation vectors from \eqref{f:outer}. For an evaluation at
$-a+p/D$, the negative valuations on the row side at index $a$ are
bounded below by $-2s_a,\ldots,-1$ (one for each order), while off $a$
they are at least $-1$ (coming from \eqref{f:full}, since
\eqref{f:rows} is $p$-integral off $a$). On the column side, the
valuations at index $a$ are bounded below by $-s_a,\ldots,-1$, and off
$a$ every entry is $p$-integral. Indeed, the corrections in \eqref{f:g} are
regular at $-a+p/D$, their second component does not enter
\eqref{f:outer}, and in the column additions using \eqref{f:span} the
full first columns still carry $p^{s+1}$ after division by $p$. Since
expanding an evaluation determinant uses distinct indices on each side,
a single evaluation at $a$ lowers the valuation by at most $3s_a$, and a
second evaluation at the same $a$ lowers it by at most a further
$3s_a-2$ (when $s_a=1$, the second evaluation must choose a column off
$a$ if the first used the unique first column at $a$).

All row and column transformations consist of a bounded number of
simultaneous operations with bounded pole orders and bounded powers of
$p$ in their denominators, so their entries have uniformly bounded
valuations from below. Collecting the determinant valuations computed
in \S\ref{f:poles}, \S\ref{f:changes}, and the clearing of
\eqref{f:span} together with the evaluation bounds yields precisely
$C_p$ in \eqref{f:cost}. In particular, for $\chi_p=1$ we obtain
$v_p(\widetilde\Delta)\ge-C_p+G_p-O(1)$ by \eqref{f:jacobi}.

We return to $R_p$ for the two unconditional rank estimates. If a
short pair exists, then $p>2\sigma\ell\ge4\ell/3$. There are no full
pairs and every pair has $c\ge p-\ell>p/4$. A short pair itself has
$c>m\ge2\ell/3>p/3$. The terms involving $h_I$ from other, mixed
pairs are regular at its poles and vanish modulo $p$ on its scaled
rows by separation and the factors of $p$ in the scaling.

Consider the four rows $p^rE_{a,r}$ with $a\in\{c,b\}$ and $r=1,2$
at a short pair. By \S\ref{f:other} their restrictions to the unpaired
first columns have rank at most one, with the sole possible direction
$g(-c)$. First columns at other pairs vanish there modulo $p$.
Second columns at other indices give no pole of order three or five.
At this pair a third-order coefficient requires $r=2$, and the
factor $p^2$ covers the denominator $p$ in \eqref{f:divided} with a
power to spare. Only the two first columns of this pair can increase
the rank, so the four rows have rank at most three modulo $p$.
By an invertible change among them we can divide one row of $\mathcal K$ by
$p$. Its entries in \eqref{f:outer} were divisible by $p$ before
division. Repeating this at each short pair saves $m_{ss}$ powers
without changing the evaluation bounds.

For $p>2\ell$ there are no pairs. Take the rows $E_{a,1}$ with
$m<a\le\min(\ell,\lfloor p/3\rfloor)$. Their products with any
column have poles of order at most two, since a column at the same
index has order one. The second columns are zero on these rows.
In the first columns the simple coefficients sum to zero, so
\eqref{f:fp} after the subtractions \eqref{f:outer} gives
\eqref{f:external} without any condition on $\alpha,\beta$. The rank
is at most $n_{\rm ext}$ modulo $p$, and row reduction within this list
allows division of $d_p$ rows by $p$.

At each selected index there is at most one evaluation in
\eqref{f:outer}. The divided rows cost at most two powers of $p$
there, as allowed for a short index. At all other indices they cost
at most one power, within both allowances $2s_a$ and $2s_a-1$.
The column vectors are unchanged. The two unconditional savings have
disjoint ranges, so \eqref{f:jacobi} gives
\[
 v_p(\Delta(A_1,A_2))\ge-C_p+m_{ss}+d_p-O(1).
\]
Specialising and taking the larger of this bound and the one for
$\chi_p=1$ proves Proposition~\ref{f:val}.

\subsection{Summation over the primes and proof of Theorem~\ref{thm:A}}\label{f:summation}

For $t\ge0$ put $h=\min(1,(t-1)_+)$, $v_t=(h-t/3)_+$ and
\[
 \begin{aligned}
 b_\sigma(t)&=(\min(t-\sigma,t/4)+t-1)_+,&
 o_\sigma(t)&=(t/3-\max(t/4,t-\sigma))_+,\\
 B_\sigma(t)&=(\min(t/2,t-\sigma)-\max(t-1,t/3))_+,&
 C_{ss,\sigma}(t)&=(t/2-\max(t-1,\sigma))_+,\\
 D_\sigma(t)&=(1-\sigma-|t/3-1|)_+.
 \end{aligned}
\]
For $t=p/\ell\le1$ we have $b_p=\ell b_\sigma(t)+O(1)$ and
$o_p=\ell o_\sigma(t)+O(1)$. For $t>1$, the counts $m_I,m_2,m_{ss}$
are $\ell$ times $o_\sigma,B_\sigma,C_{ss,\sigma}$, respectively, up
to $O(1)$. Also $S(L)=\ell(h+\min(h,\sigma))+O(1)$ and
$v=\ell v_t+O(1)$. We have $d_p=\ell D_\sigma(t)+O(1)$, since
$n_{\rm ext}=\ell(t/3-1)_++O(1)$ for $2<t\le4$ and
$n_{\rm ext}=p/12+O(1)$ for $t>4$.

For $t>1$ put
\[
 G_\sigma(t)=\big(h+\min(h,\sigma)-t/12-2v_t
                  -B_\sigma(t)-C_{ss,\sigma}(t)+o_\sigma(t)\big)_+
\]
and set $G_\sigma(t)=0$ for $t\le1$. On the intervals
$(1,3/2]$, $(3/2,2]$ and $(2,\infty)$, respectively,
$B_\sigma+C_{ss,\sigma}-o_\sigma$ equals $2t/3-\sigma$,
$t-h-\max(h,\sigma)$ and $0$. Thus
\begin{equation}\label{f:gain}
 \begin{aligned}
 G_\sigma(t)&=\left(\min\left\{\frac{5t}4-2+\sigma,\
               \frac{7t}{12}-1+\sigma,\ 1+\sigma-\frac t{12}\right\}\right)_+,\\
 Y_\sigma(t)&=G_\sigma(t)-D_\sigma(t).
 \end{aligned}
\end{equation}
Where $C_{ss,\sigma}>0$ we have $4/3<t<2$, so the minimum is
positive. Where $D_\sigma>0$ we have $2<t<4$ and
$G_\sigma>1/3\ge D_\sigma$. In particular $Y_\sigma\ge0$, and
\eqref{f:localgain} gives
\[
 (G_p-m_{ss})_+=\ell G_\sigma(t)+O(1),\qquad
 (G_p-m_{ss}-d_p)_+=\ell Y_\sigma(t)+O(1).
\]

We next compute the unconditional cost
\begin{equation}\label{f:integralcost}
 \sum_{\sqrt{4\ell}<p\le22\ell}(C_p-m_{ss}-d_p)\log p
                   =(A_\sigma+o(1))\ell^2.
\end{equation}
Each count in \eqref{f:cost} is, up to $O(1)$, the length of an
interval in the variable $x=a/\ell$ or $c/\ell$ times $\ell$.
By the prime number theorem we may integrate these lengths over $t$.
For the first sum in \eqref{f:cost}, integration over $0<t<1+x$
and $0<x<1$ gives $3+8\sigma+4\sigma^2$. On $0<t<1$ we have
\[
 b_\sigma=(2t-1-\sigma)_+-(3t/4-\sigma)_+,\qquad
 (b_\sigma-o_\sigma)_+=(23t/12-1-\sigma)_+.
\]
The saving from $J_p$ is therefore
\[
 J_\sigma=\int_0^1\big(2b_\sigma+(b_\sigma-o_\sigma)_+\big)\,dt
 =\frac{(1-\sigma)^2}2-\frac43\left(\frac34-\sigma\right)^2
       +\frac6{23}\left(\frac{11}{12}-\sigma\right)^2.
\]
The two sums over unpaired indices contribute
\[
 \begin{aligned}
 &\int_0^1\big((3+3\mathbf1_{x\le\sigma})(3x-1)_+
              +(1+3\mathbf1_{x\le\sigma})(2x-1)_+\big)\,dx\\
 &\hspace{25mm}=\frac94+\frac{(3\sigma-1)^2}2
                             +\frac{3(2\sigma-1)^2}4.
 \end{aligned}
\]
For mixed pairs use $x=c/\ell$ and $y=b/\ell$, so $t=x+y$.
The domain is $\sigma<y<1$, $1-y<x<\sigma$ up to its boundary.
The values $\nu_0,\nu_1,\nu_2$ are $-3,0,2$, changing at $x=y/3$ and
$x=y/2$. Hence their contribution is
\[
 M_\sigma=\int_\sigma^1\big(-3(4y/3-1)_++2(\sigma-y/2)\big)\,dy
          =-\frac18+2\sigma(1-\sigma)-\frac{1-\sigma^2}2.
\]
The remaining terms are $2\int_\sigma^1(y-\sigma)\,dy=(1-\sigma)^2$
from the short pairs, $\int_1^\infty o_\sigma(t)\,dt
=(3\sigma/2-1)(\sigma-2/3)/2$ from $m_I$, and
$-\int_0^\infty D_\sigma(t)\,dt=-3(1-\sigma)^2$ from $d_p$.
Adding gives
\[
 A_\sigma=\frac{3401}{276}\sigma^2+\frac{11}{23}\sigma
                   +\frac{333}{46}-3(1-\sigma)^2.
\]

For $p\le\sqrt{4\ell}$, the pole differences and \eqref{eq:H} give a
Gauss valuation of at least $-O(\log(4\ell)/\log p)$ for every entry
of $M$. For $p>22\ell$ all entries lie in $R_p$. Thus after
specialisation the primes outside \eqref{f:integralcost} contribute
at most $O(\ell^{3/2}\log(2\ell))$ to the logarithm of the denominator
of $\widetilde\Delta$. Since $Y_\sigma$ vanishes outside $[1,21]$,
the product formula for $\widetilde\Delta$, Lemma~\ref{f:minor} and
Proposition~\ref{f:val} now give, on division by $\ell$,
\begin{equation}\label{f:sum}
 \sum_p\chi_pY_\sigma(p/\ell)\log p
       \le A_\sigma\ell+2\sigma\log H_5+o(\ell).
\end{equation}
The error is independent of $\alpha,\beta$.

We combine six instances of \eqref{f:sum}. Take
$\sigma_1=23/31$, $t_1=143/7$, $w_1=5/7$ and, for $1\le i<6$, put
\begin{equation}\label{f:scales}
 \sigma_{i+1}=\frac34,\qquad
 w_{i+1}=\frac47\big(1+(1-\sigma_i)w_i\big),\qquad
 t_{i+1}=\frac{7w_it_i}{w_{i+1}}.
\end{equation}
Set
\[
 \mathcal W(x)=\sum_{i=1}^6 w_iY_{\sigma_i}(t_ix),\qquad
 U=\int_0^1\min(1,\mathcal W(x))\,dx,\qquad V=\sum_{i=1}^6\frac{w_iA_{\sigma_i}}{t_i}.
\]
For large $X$ round $X/t_i$ down to a multiple $\ell_i$ of the
denominator of $\sigma_i$. Since each $Y_{\sigma_i}$ is Lipschitz, replacing
$p/\ell_i$ by $t_ip/X$ changes each weight by $O(1/X)$ for $p\le X$.
Let $N_5(X)$ count the primes $7\le p\le X$ with $p\nmid d$ for which
\eqref{f:cong} fails. For each $7\le p\le X$ its indicator is at least
\[
 \min(1,\mathcal W(p/X))-\chi_p\mathcal W(p/X)-\mathbf1_{p\mid d}.
\]
Multiplying by $\log p$ and summing, we obtain by \eqref{f:sum} and
the prime number theorem
\[
 N_5(X)\log X\ge (U-V)X-2\sum_{i=1}^6\sigma_iw_i\log H_5-\log d-o(X).
\]
Here $\sum_{p\mid d}\log p\le\log d$ enters only once. As in
\S\ref{sec:three}, using $N_5(X)\le\pi(X)$ gives the uniform estimate
\begin{equation}\label{f:bound}
 \frac{N_5(X)}{\pi(X)}\ge U-V-K\frac{\log H_5}{X}-o(1),\qquad
 K=1+2\sum_{i=1}^6\sigma_iw_i=\frac{25812747}{3647119}<7.078.
\end{equation}

To evaluate $U$, note that $w_2=1028/1519$ and
$w_{i+1}=(4+w_i)/7$ for $i\ge2$. Hence $2/3<w_i<16/23$ for $i\ge2$
and $7<R_i=t_{i+1}/t_i<15/2$ for $1\le i<6$. Only adjacent supports
can overlap. On such an overlap put $u=t_ix$. Then $R_iu>7$, so
the second summand lies on its last linear segment. By \eqref{f:scales},
\[
 w_iY_{\sigma_i}(u)+w_{i+1}Y_{3/4}(R_iu)
  =1+w_i\big(Y_{\sigma_i}(u)+1-\sigma_i-7u/12\big)\le1,
\]
where the inequality follows from \eqref{f:gain} on the support of
$Y_{\sigma_i}$. For $i\ge2$ each summand alone is less than one,
since $\max Y_{3/4}=23/16$. The first summand exceeds one only on the
two segments meeting at $t_1x=3(2-\sigma_1)$. From \eqref{f:gain},
the vertex and intersections with height one are
\[
 x_*=\frac{63}{341},\qquad \mathcal W(x_*)=\frac{885}{868},\qquad
 x_-=\frac{3976}{22165},\qquad x_+=\frac{4452}{22165}.
\]
Thus the excess is a single triangle of area
\begin{equation}\label{f:clipping}
 \int_0^1(\mathcal W(x)-1)_+\,dx
 =\frac12(x_+-x_-)(\mathcal W(x_*)-1)=\frac{289}{1374230}.
\end{equation}

The successive abscissae of the vertices of $Y_\sigma$ are
$4(2-\sigma)/5$, $3/2$, $3\sigma$, $3(2-\sigma)$ and
$12(1+\sigma)$. Integration of the linear pieces gives
\[
 \begin{array}{cccc}
 \sigma&A_\sigma&\int_0^\infty Y_\sigma(t)\,dt&
                    \int_0^\infty Y_\sigma(t)\,dt-A_\sigma\\ \midrule
 23/31 &121301/8556&286173/19220&472141/663090\\
 3/4   &21111/1472&241/16&1061/1472
 \end{array}
\]
Only the first summand extends beyond $x=1$. Subtracting its tail
and \eqref{f:clipping} gives
\[
 \begin{aligned}
 \mathcal L_6=U-V
 &=\frac{w_1}{t_1}\left(\frac{472141}{663090}
       -\frac{(12(1+\sigma_1)-t_1)^2}{24}\right)
    +\frac{1061}{1472}\sum_{i=2}^6\frac{w_i}{t_i}
    -\frac{289}{1374230}\\
 &=\frac{16874962126720011339}{600230213750425137880}>0.02811414.
 \end{aligned}
\]

Finally, for a primitive triple in Theorem~\ref{thm:A} with $a_5\ne0$,
take
\[
 \alpha=-\frac{5a_3}{3a_5},\qquad \beta=-\frac{5a_0}{a_5}.
\]
Reduction to a common denominator gives $d\le3H$ and $H_5\le15H$.
For $p\ge7$, primitivity implies $p\mid d$ exactly when $p\mid a_5$.
At every remaining prime \eqref{f:cong} is equivalent to vanishing
of the given form. Hence \eqref{f:bound} gives the asserted bound,
with the term $K(\log 15)/X$ absorbed in the error. Taking the larger
of the uniform errors here and in \S\ref{sec:three}, and increasing
it on a bounded interval if necessary, proves Theorem~\ref{thm:A}
for every $X\ge7$.
\section{An estimate for rational affine subspaces}\label{m:section}

We now let the number of odd weights grow. In this section we prove a
uniform upper density bound (Theorem~\ref{thm:affine}) for the primes at
which the tuple of finite zeta residues falls into a given rational
affine subspace, even after omitting an arbitrary subset of weights.
This single estimate will yield both Theorem~\ref{thm:B} and
Theorem~\ref{thm:C} in \S\ref{sec:deductions}, with the freedom to
discard exceptional weights before taking the limit over primes driving
the sharper exponent in Theorem~\ref{thm:C}.

\begin{theorem}\label{thm:affine}
There is an absolute constant $c_*>0$ with the following property. Let
$J$ be a sufficiently large integer, let $0\le L\le c_*J$, and let $S$
be a subset of $I_J\cap(L,J]$ of cardinality $s$. Put
\[
 T=(I_J\cap(L,J])\setminus S.
\]
If $H\ge1$ is an integer and $V\subseteq\mathbb Q^T$ is a rational
affine subspace of dimension at most $H-1$, then
\begin{equation}\label{m:affine}
 \overline d\{p:(z_{j,p})_{j\in T}\in V(\mathbb F_p)\}
 \ll \log(2J)\left(\frac{H(H+s)}{J}+\frac{s^3}{J^2}\right).
\end{equation}
The implied constant is absolute.
\end{theorem}

Here $V(\mathbb F_p)$ denotes the image obtained by reducing a fixed
rational affine parametrisation of $V$ modulo $p$ and letting the
parameters range over $\mathbb F_p$. Changing the parametrisation
affects only finitely many primes, so the upper relative density in
\eqref{m:affine} is well defined. In particular, taking $L=s=0$ gives an
upper relative density $O(H^2\log(2J)/J)$.

To construct the required matrix, we apply Hasse derivatives of $d$
distinct even orders to a generating series built from $H_b$ and the
parametrisation of $V$, and multiply the resulting series by $e$
consecutive monomials. This produces $de$ main rows for each basis
function $E_{a,r}$. Although an omitted weight $j\in S$ can enter all of
these rows, its contributions involve only powers of the variable inside
an interval of length at most $2d+e$. It is this compression of the
auxiliary rows that yields the term $s^3/J^2$ in \eqref{m:affine}.

\subsection{Construction of the matrix}

Write the negated affine subspace $-V$ in parametric form as
\[
 -V=\left\{v^0+\sum_{\lambda=1}^{H-1}u_\lambda v^\lambda:
                                     u_\lambda\in\mathbb Q\right\},
 \qquad
 V_\lambda(w)=\sum_{j\in T}K(j)v^\lambda_j w^{j-1},
\]
allowing some direction vectors $v^\lambda$ to vanish; the minus sign
accounts for the relation $y_{j,p}=-z_{j,p}$. Using the notation of
\S\ref{sec:translation}, set
\[
 U_{0b}(w)=H_b(w)+V_0(w),\qquad
 U_{\lambda b}(w)=V_\lambda(w)\quad(1\le\lambda<H).
\]
We denote the Hasse derivatives by $D_w^{[\ell]}F(w)=[X^\ell]F(w+X)$.
Fix the parameters
\[
 R=2048,\qquad B=\lfloor J/2\rfloor,\qquad
 1\le e\le d,\qquad B+R+2d\le J.
\]
The integers $d$ and $e$ will be chosen in terms of $J,H,s$ at the end
of the proof. Until then, $d,e$ and the data of Theorem~\ref{thm:affine}
are held fixed while a parameter $m$ tends to infinity.

The columns of our rational matrix $M$ are indexed by pairs $(b,n)$ with
$1\le b\le m$ and $-R\le n<B$. For each $1\le a\le m$ and $1\le r\le R$,
we include the rows whose $(b,n)$-entries are given by
\begin{equation}\label{m:rows}
 [w^n]\,E_{a,r}(b-w)\,w^i D_w^{[\ell]}\big(wU_{\lambda b}(w)\big),
 \qquad
 \begin{gathered}
 0\le i<e,\quad 0\le\lambda<H,\\
 \ell=2,4,\ldots,2d.
 \end{gathered}
\end{equation}
Negative values of $n$ are included because the case $a=b$ is permitted.
We refer to the $N=deRm$ rows with $\lambda=0$ as the main rows. To the
remaining rows we adjoin, for each $1\le a\le m$ and $1\le r\le R$, the
rows
\begin{equation}\label{m:extra}
 [w^n]\,E_{a,r}(b-w)w^q,\qquad q\in D,
\end{equation}
where
\[
 D=\{j-\ell+i:j\in I_J\setminus T,\ j\ge\ell,\,
                 \ell\in\{2,4,\ldots,2d\},\ 0\le i<e\}.
\]
For a given pair $(a,r)$, each exponent $q\in D$ contributes just one
row. An omitted weight $j\in S$ produces exponents in $[j-2d,j+e-3]$,
whereas the entire initial interval $j\le L$ contributes exponents
contained in $[0,L+e-1]$. Hence
\begin{equation}\label{m:cost}
 |D|\le s(2d+e)+L+e.
\end{equation}
We call all rows other than the main rows auxiliary, and write $r_*$ for
their rank over $\mathbb Q$. Throughout the next four subsections we
assume the room condition
\begin{equation}\label{m:room}
 B-e>2R\big(Hde+|D|+e+1\big).
\end{equation}

\subsection{A determinant of translates and rational rank}

To show that the main rows are linearly independent over $\mathbb Q$
modulo the auxiliary rows, we extend the residue obstruction following
\eqref{eq:shift} to higher-order poles. Write $D^{[v]}=D_t^{[v]}$. If a
finite rational linear combination $\sum_v c_v D^{[v]}f(t)$ equals
$h(t+1)-h(t)$ for some $h\in\mathbb Q(t)$, then every $c_v$ vanishes.
Indeed, for any rational difference $h(t+1)-h(t)$, the Laurent
coefficients of a fixed negative order sum to zero over the orbit
$-1/4+\mathbb Z$ by telescoping. On this orbit, however, $f$ has only a
single simple pole at $-1/4$, whose contribution to $D^{[v]}f$ consists
of a single negative power of order $v+1$.

\begin{lemma}\label{m:shifts}
Let $Q_1,\ldots,Q_u\in\mathbb Q[t]$ be linearly independent over
$\mathbb Q$, and let $(C_{\rho,j,v})_{j,v}$ ($1\le\rho\le h$) be
linearly independent arrays of rational numbers indexed by $1\le j\le u$
and a finite set of nonnegative integers $v$. Put
$g_{\rho j}=\sum_v C_{\rho,j,v}D^{[v]}f$. Then the $(u+h)\times(u+h)$
matrix with rows
\begin{equation}\label{m:iterate}
 \left(
   \left(\sum_{j=1}^u Q_j(t+\nu)
                \sum_{n=0}^{\nu-1}g_{\rho j}(t+n)\right)_{\rho=1}^h
     \ \bigg|\,
   \big(Q_j(t+\nu)\big)_{j=1}^u
 \right),
 \quad 0\le\nu<u+h,
\end{equation}
has nonzero determinant in $\mathbb Q(t)$.
\end{lemma}

\begin{proof}
Write $G=(g_{\rho j})$ and let $\sigma$ denote the shift operator
$t\mapsto t+1$ on $\mathbb Q(t)$. Consecutive rows of \eqref{m:iterate}
are generated by the invertible $\sigma$-semilinear map
\[
 (P,Q)\longmapsto
       \big(\sigma P+(\sigma Q)G^{\mathsf T},\sigma Q\big).
\]
If the rows of \eqref{m:iterate} were linearly dependent over
$\mathbb Q(t)$, the $\mathbb Q(t)$-span of the rows preceding the first
dependence would be mapped into itself, and therefore onto itself by
invertibility. This proper subspace would consequently contain all rows
of \eqref{m:iterate}.

We check that the projection of this subspace onto the last $u$
coordinates is surjective, which follows once the $u\times u$ matrix
with entries $Q_j(t+\nu)$ ($0\le\nu<u$) has nonzero determinant. After a
constant change of basis we may assume that the polynomials $Q_j$ have
distinct degrees $n_j$. Replacing successive rows by forward differences
of orders $0,\ldots,u-1$ yields, as the coefficient of degree
$\sum_j n_j-\binom u2$ in the determinant, the product of the leading
coefficients times the Vandermonde determinant in the $n_j$, since the
falling factorial of order $\nu$ is monic of degree $\nu$. This
determinant is therefore nonzero.

It follows that projection onto the first $h$ coordinates is injective
on the annihilator of the row space. On column vectors in the
annihilator, the induced semilinear map is
\[
 (a,b)\longmapsto
    \big(\sigma a,\sigma b-G^{\mathsf T}\sigma a\big),
\]
so the projected subspace of $\mathbb Q(t)^h$ is stable under $\sigma$.
By uniqueness of the reduced row echelon form, a reduced basis matrix of
this projected subspace is fixed by $\sigma$. Since every periodic
rational function is constant (it can have no finite pole, and no
nonconstant polynomial is periodic), the projection contains a nonzero
constant vector $a\in\mathbb Q^h$. Uniqueness of its lift $(a,b)$ in the
annihilator forces $\sigma b-G^{\mathsf T}\sigma a=b$, that is,
\[
 \sigma b_j-b_j=\sum_{\rho=1}^h a_\rho g_{\rho j}
             \qquad(1\le j\le u).
\]
By the residue observation preceding the lemma, this forces
$\sum_\rho a_\rho C_{\rho,j,v}=0$ for all $j,v$, contradicting the
linear independence of the arrays $(C_{\rho,j,v})_{j,v}$.
\end{proof}

We now apply Lemma~\ref{m:shifts} to establish that the main rows add
full rank $N$ to the auxiliary rows over $\mathbb Q$.

\begin{lemma}\label{m:rationalrank}
Under \eqref{m:room}, we have $\operatorname{rank}_{\mathbb Q} M=r_*+N$
for all sufficiently large $m$.
\end{lemma}

\begin{proof}
Suppose for contradiction that there exists a $\mathbb Q$-linear
dependence among the rows of $M$ in which some main row has a nonzero
coefficient. For each triple $(\lambda,i,\ell)$ in \eqref{m:rows} and
each exponent $q\in D$ in \eqref{m:extra}, gather the corresponding
linear combination of the functions $E_{a,r}(t)$ and multiply it by
\[
 F(t)=\prod_{a=1}^m(t^2-a^2)^R.
\]
This produces polynomials in $\mathbb Q[t]$ of degree strictly less than
$2mR$. Comparing principal parts at the negative integers $-1,\ldots,-m$
before multiplying by $F$ shows that at least one polynomial arising from
$\lambda=0$ is nonzero. Choose a $\mathbb Q$-basis $Q_1,\ldots,Q_u$ for
the span of all these polynomials, noting that $u\le Hde+|D|$.

At each $b\in\{1,\ldots,m\}$, set $w=b-t$ and define
\[
 S_b(t)=H_b(b-t)=\sum_{n=1}^b f(t-n).
\]
Because $\ell$ is even, the term involving $H_b$ inside the
differentiated factor of \eqref{m:rows} expands as
\begin{equation}\label{m:diff}
 w^iD_w^{[\ell]}\big(wH_b(w)\big)
       =w^{i+1}D^{[\ell]} S_b(t)-w^iD^{[\ell-1]} S_b(t).
\end{equation}
Express each polynomial coefficient in the basis $Q_1,\ldots,Q_u$. For
each outer power $w^\nu$ ($0\le\nu\le e$), collect the coefficients of
the terms $Q_j(t)D^{[v]}S_b(t)$ into an array indexed by $(j,v)$. At
least one such array is nonzero, because the terms with even $v=\ell$ in
\eqref{m:diff} recover the main-row coefficients for that $\ell$ with
distinct powers $w^{i+1}$.

Let $(C_{\rho,j,v})_{j,v}$ ($1\le\rho\le h$) be a $\mathbb Q$-basis of
the span of these arrays, so that $1\le h\le e+1$. Collecting like
terms, the assumed row dependence translates into the congruence
\begin{equation}\label{m:local}
 \sum_{\rho=1}^h P_\rho(w)
        \sum_{j,v} C_{\rho,j,v}Q_j(t)D^{[v]}S_b(t)
        +\sum_{j=1}^u Q_j(t)A_j(w)
                 \equiv 0\pmod{w^B}
\end{equation}
for every $1\le b\le m$. Here $P_\rho\in\mathbb Q[w]$ are polynomials of
degree at most $e$, not all zero, and $A_j\in\mathbb Q[w]$ gather the
contributions of $V_\lambda$ and \eqref{m:extra}. Both $P_\rho$ and
$A_j$ are independent of $b$, since they are formed from the fixed
coefficients of the row dependence and the polynomials $V_\lambda$.
The congruence modulo $w^B$ follows because the columns test all powers
of $w$ from $-R$ through $B-1$ and no lower power occurs before
multiplication by $F$.

Let $M_0(t)$ be the $n_0\times n_0$ matrix of Lemma~\ref{m:shifts}
associated with $Q_1,\ldots,Q_u$ and the arrays $(C_{\rho,j,v})$, where
$n_0=u+h$. Whenever $1\le b\le m-n_0+1$, apply \eqref{m:local} at
$b+\nu$ with variable $t+\nu$ for $0\le\nu<n_0$. Then $w=b-t$ is
unchanged and
\[
 S_{b+\nu}(t+\nu)=S_b(t)+\sum_{n=0}^{\nu-1}f(t+n).
\]
The resulting $n_0$ congruences state that $M_0(t)$ annihilates modulo
$w^B$ the column vector with entries
\[
 P_\rho(w)\quad (1\le\rho\le h),\qquad
 A_j(w)+\sum_{\rho,v}P_\rho(w)C_{\rho,j,v}D^{[v]}S_b(t)
                                        \quad (1\le j\le u).
\]
Every entry of $M_0(t)$ is regular at $t=b$. Multiplying on the left by
the adjugate of $M_0(t)$ and picking a nonzero polynomial $P_\rho(w)$
(which vanishes at $w=0$ to order at most $e$) shows that $\det M_0(t)$
vanishes at $t=b$ to order at least $B-e$.

By Lemma~\ref{m:shifts}, $\det M_0(t)$ is a nonzero rational function.
Its denominators arise solely from translates of $f$ through fewer than
$n_0$ steps and their derivatives of order at most $2d$. Clearing these
denominators yields a nonzero polynomial of degree at most
$n_0(2mR-1)+O_{J,H}(1)$. Counting zeros
at $t=1,\ldots,m-n_0+1$ therefore gives
\[
 (m-n_0+1)(B-e)\le n_0(2mR-1)+O_{J,H}(1).
\]
Since $n_0=u+h\le Hde+|D|+e+1$, this contradicts \eqref{m:room} once
$m$ is sufficiently large.
\end{proof}

\subsection{Reduction modulo a prime}

Choose a positive integer $\Gamma$ clearing the denominators of all
vectors $v^\lambda$. We consider primes $p$ satisfying
\begin{equation}\label{m:prime}
 p>\max(4m,J+1),\qquad p\nmid\Gamma,
\end{equation}
for which every entry of $M$ is $p$-integral. The next lemma bounds the
rank of $M$ modulo $p$ whenever the tuple of finite zeta residues lies
in $V(\mathbb F_p)$.

\begin{lemma}\label{m:modprank}
If $p$ satisfies \eqref{m:prime} and $(z_{j,p})_{j\in T}\in V(\mathbb F_p)$,
then
\[
 \operatorname{rank}_{\mathbb F_p} M
 \le r_*+e\big(p+2(R+1)m\big).
\]
\end{lemma}

\begin{proof}
By hypothesis, there exist parameters $u_\lambda\in\mathbb F_p$
($1\le\lambda<H$) such that
\[
 y_{j,p}=v^0_j+\sum_{\lambda=1}^{H-1}u_\lambda v^\lambda_j
                    \qquad(j\in T).
\]
For each $(i,\ell,a,r)$, add to the main row \eqref{m:rows} the
corresponding rows with $1\le\lambda<H$ multiplied by $u_\lambda$. In
addition, for each omitted index $j\in I_J\setminus T$ with $j\ge\ell$,
add
\[
 K(j)y_{j,p}\binom j\ell
 \quad\text{times the row in \eqref{m:extra} with }q=j-\ell+i.
\]
Terms with $j<\ell$ are annihilated by $D_w^{[\ell]}$. These row
operations preserve $\operatorname{rank}_{\mathbb F_p}M$ and replace
$U_{0b}(w)$ in the main rows by
\[
 U_b(w)=H_b(w)+\sum_{j\in I_J}K(j)y_{j,p}w^{j-1}.
\]
The auxiliary rows have rank at most $r_*$ over $\mathbb F_p$, by
reduction of their minors. It therefore suffices to bound the rank of
the modified main rows.

For a rational function $P$ over $\mathbb F_p$, write $P^*(t)$ for the
constant term in its Laurent expansion at $t$, which agrees with $P(t)$
at every regular point. Define $W_p(t)=W(t/p)$ on the representatives
$1,\ldots,p-1$ and set $W_p(0)=0$. In all sums below, the variables
$t,v$ range over $\mathbb F_p$. Put
\[
 Z_{b,j}=\sum_t W_p(t)\big((t+b)^{-j}\big)^*.
\]
By Lemma~\ref{lem:translation}, we have $[w^j](wU_b(w))=Z_{b,j}$ for
all $2\le j\le J$. To transfer the Hasse derivatives in \eqref{m:rows}
from the series $wU_b(w)$ onto summation weights, define for each
$\ell\in\{2,4,\ldots,2d\}$
\[
 W_\ell(t)=(-1)^\ell\sum_v W_p(v)[X^\ell]
                      \big(1-(v+X-t)^{p-1}\big)
          =-\sum_{v\ne t}\frac{W_p(v)}{(v-t)^\ell}.
\]
Then $W_\ell$ is an odd function on $\mathbb F_p$ with
$W_\ell(-b)=-Z_{b,\ell}$. We verify that for all $j\ge1$ with
$j+\ell\le J$,
\begin{equation}\label{m:transfer}
 \sum_t W_\ell(t)\big((t+b)^{-j}\big)^*
     =\binom{j+\ell}{\ell} Z_{b,j+\ell}.
\end{equation}
Indeed, Lagrange interpolation gives
$P(v+X)=\sum_t P(t)\big(1-(v+X-t)^{p-1}\big)$ for every polynomial $P$
over $\mathbb F_p$ of degree less than $p$. Applying this to
$P(X)=(X+b)^{p-1-j}$ and extracting $[X^\ell]$ gives a polynomial that
vanishes at $v=-b$ because $p-1-j>\ell$. Using the identity
$(-1)^\ell\binom{p-1-j}{\ell}=\binom{j+\ell}{\ell}$ in $\mathbb F_p$
and summing against $W_p(v)$ yields \eqref{m:transfer}.

Consider first the block of modified main rows with $i=0$ restricted to
columns with $1\le n<B$. Abbreviate $E=E_{a,r}$ and $O=O_{b,n}$, and let
$O_{\mathrm{reg}}(-a+x)$ denote the regular part of the Laurent
expansion of $O$ at $-a$. We claim that
\begin{align}
 \frac12\sum_t W_\ell(t)E^*(t)O^*(t)
 &=\sum_{j=0}^{n+r}\binom{j+\ell}{\ell} Z_{b,j+\ell}
                           [w^{n-j}]E(b-w) \notag\\
 &\quad+\sum_{j=0}^r\binom{j+\ell}{\ell} Z_{a,j+\ell}
                           [x^{r-j}]O_{\mathrm{reg}}(-a+x).
 \label{m:twopoles}
\end{align}
To prove \eqref{m:twopoles}, begin by replacing $E^*(t)O^*(t)$ with
$(EO)^*(t)$. At $-b$, writing $w=t+b$, the principal part of $O$ is
$w^{-n}$ and $E(-b+w)=E(b-w)$; at $-a$, writing $x=t+a$, the principal
part of $E$ is $x^{-r}$. When $a=b$, the product of the two principal
parts has already been accounted for at $-b$. Hence the principal
coefficients of the odd proper rational function $EO$ at the negative
poles are precisely the coefficients extracted on the right of
\eqref{m:twopoles} for $j>0$. By oddness, opposite poles contribute
equally, so \eqref{m:transfer} produces the two sums over $j>0$. Next,
passing from $(EO)^*(t)$ to $E^*(t)O^*(t)$ at $t=-b$ subtracts
$[w^n]E(b-w)$, and at $t=-a$ subtracts $[x^r]O_{\mathrm{reg}}(-a+x)$
(both subtractions occur when $a=b$). Multiplying by $W_\ell$ and
combining opposite poles yields precisely the $j=0$ terms in
\eqref{m:twopoles}.

Because $n+r+\ell\le B-1+R+2d<J$, the first sum on the right of
\eqref{m:twopoles} equals $[w^n]E(b-w)D_w^{[\ell]}(wU_b(w))$, which is
the $(b,n)$-entry of the modified main row with $i=0$. On the left of
\eqref{m:twopoles}, every row is a linear combination of the same $p$
vectors $(O_{b,n}^*(t))_{b,n}$ ($t\in\mathbb F_p$), independently of
$\ell$, contributing rank at most $p$. The second sum on the right lies
in the span of the $(R+1)m$ vectors
\[
 \big([x^k](O_{b,n})_{\mathrm{reg}}(-a+x)\big)_{b,n},
 \qquad 1\le a\le m,\quad 0\le k\le R.
\]
Restoring the columns $-R\le n\le0$ adds at most another $(R+1)m$ to the
rank of this block. Finally, for each $1\le i<e$, the entries of the
block with index $i$ are obtained from the $i=0$ block by shifting $n$
to $n-i$ (and inserting zeros when $n-i<-R$). Summing the rank bounds
over $0\le i<e$ completes the proof.
\end{proof}

\subsection{Shortening the sums}

Because the Hasse derivatives in \eqref{m:rows} raise the pole order of
$H_b$ up to $2d+1$, the denominators of the entries of $M$ would grow
too rapidly if we kept the full sums $H_b$ of length $b\le m$. We
therefore shorten each sum $H_b$ to length $O(m/d)$ in blocks of
consecutive columns at a small rank penalty. Assume from now on that
$d\ge1024$, and set
\[
 k=\lfloor d/512\rfloor,\qquad l_0=\lceil m/k\rceil,\qquad
 c_b=l_0\lfloor(b-1)/l_0\rfloor.
\]
Let $M'$ be the matrix obtained from $M$ by replacing $H_b$ with
$H_{b-c_b}$ in all main rows while leaving the auxiliary rows unchanged.

\begin{lemma}\label{m:short}
Over $\mathbb Q$, and over every $\mathbb F_p$ with $p$ satisfying
\eqref{m:prime}, we have
\[
 \operatorname{rank}(M-M')\le e\big(4Rmk+8m(2d+1)\big)\le \frac{N}{16}.
\]
\end{lemma}

\begin{proof}
It suffices to prove the bound over $\mathbb Q$, as all larger minors
then vanish modulo $p$. Fix $0\le i<e$. Under $t=b-w$, the difference
$H_b(w)-H_{b-c_b}(w)$ is $S_{c_b}(t)$, where $S_0=0$. By \eqref{m:diff},
each row of $M-M'$ with index $i$ is obtained by decomposing
\[
 E_{a,r}(t)D^{[\ell]}S_c(t) \qquad\text{and}\qquad
 E_{a,r}(t)D^{[\ell-1]}S_c(t)
\]
into partial fractions before substituting $t=b-w$ (with $c=c_b$),
extracting $[w^{n-i-1}]$ from the first function and $-[w^{n-i}]$ from
the second.

Both rational functions are proper. Their integer poles at $\pm a$
contribute at most $2Rm$ negative powers of linear factors for each of
the two functions and each nonzero value $c$ taken by $c_b$. For each
such power and each $c$, the resulting row vector is supported on
columns with $c_b=c$ and does not depend on $\ell$. Since $c_b$ takes at
most $k$ positive values, this accounts for at most $4Rmk$ vectors.

All remaining poles lie at $j-\delta$ with $1\le j\le c$ and
$\delta\in\mathcal D$. The principal part at $j-\delta$ comes from a
single summand of $S_c$ and is independent of $c$ once $c\ge j$. Each
pole order $1\le v\le 2d+1$ therefore produces just one vector for each
of the two functions, supported on columns with $c_b\ge j$; for
instance, for the first function this vector is
\[
 \left(\mathbf{1}_{c_b\ge j}
     [w^{n-i-1}](b-w-j+\delta)^{-v}\right)_{b,n}.
\]
Since there are at most $4m$ poles $j-\delta$ and $2d+1$ orders, this
gives at most $8m(2d+1)$ vectors. Summing over $0\le i<e$ proves the
first inequality, and the second follows from $R=2048$ and
$k\le d/512$.
\end{proof}

\subsection{Height and denominator bound for a nonzero minor}

By Lemmas~\ref{m:rationalrank} and~\ref{m:short}, for all sufficiently
large $m$ the matrix $\Gamma M'$ possesses a nonzero minor $\Delta_m$ of
order
\[
 r_*+\lfloor 15N/16\rfloor.
\]
Fix one such minor for each sufficiently large $m$. For every prime $q$,
write $v_q$ for the $q$-adic valuation normalised by $v_q(q)=1$, and
write $x_+=\max(x,0)$.

\begin{lemma}\label{m:height}
With the data of Theorem~\ref{thm:affine} and $d,e$ fixed, we have
\[
 \limsup_{m\to\infty}\frac{1}{Bm^2}
       \sum_q \big(v_q(\Delta_m)\big)_+\log q
           \ll \log(2J),
\]
where the implied constant is absolute.
\end{lemma}

\begin{proof}
The matrix $\Gamma M'$ has $C=(B+R)m$ columns. Every entry has absolute
value $O_{J,V,H}(m)$, since nonzero sums and differences of two indices
in $\{1,\ldots,m\}$ have absolute value at least one, the arguments
$n'+\delta$ occurring in $H_{b-c_b}$ are at least $1/4$, and only
bounded orders of expansion appear for fixed $J$. Hadamard's inequality
therefore gives
\[
 \log|\Delta_m|\le O_{J,V,H}(m\log(2m)).
\]
By the product formula, it remains to bound
$\sum_q (-v_q(\Delta_m))_+\log q$.

Consider first the small primes $q\le m/B$, and put
$a_q=\lfloor\log(4m)/\log q\rfloor$. We check that every entry of
$\Gamma M'$ has $q$-adic valuation at least $-Ja_q$. In \eqref{m:rows},
a term involving $[w^h]E_{a,r}(b-w)$ contributes a denominator from
$E_{a,r}$ of exponent at most $r+h$ in a nonzero integer of absolute
value at most $2m$ (when $h=-r$ the coefficient is integral). The
accompanying denominator from an endpoint argument $n'+\delta$ has
numerator at most $4m$ and exponent $n-i-h+\ell$. The sum of these two
exponents is at most $B+R+2d\le J$, while the polynomial terms and
\eqref{m:extra} need only the first bound. Hence every entry has
valuation at least $-Ja_q$, so the primes $q\le m/B$ contribute at most
\[
 CJ\sum_{q\le m/B}a_q\log q
 \le CJ\pi(m/B)\log(4m)\ll Bm^2
\]
as $m\to\infty$, by the prime number theorem and $J\asymp B$.

For the larger primes $q>m/B$, we perform a single column transformation
valid simultaneously on all rows. Let $\mathcal R_b$ be the multiset
consisting of all numbers in the first column of the table below that
have positive $q$-adic valuation, counted with the multiplicities in the
last column.
\[
 \begin{array}{ccc}
  n'+\delta & 0\le n'< b-c_b,\quad\delta\in\mathcal D & 2d+1\\
  b\pm a\ne0 &1\le a\le m & R
 \end{array}
\]
For sufficiently large $m$ we have $q>3$. Interpret the entries of any
row at column index $b$ as the coefficients of the series in
\eqref{m:rows} or \eqref{m:extra} (with shortening and factor $\Gamma$
understood), multiplied by $w^R$ and reduced modulo $w^{B+R}$. Multiply
this truncated power series by the polynomial
\[
 P_b(w)=\prod_{\nu\in\mathcal R_b}(\nu-w) \pmod{w^{B+R}}.
\]
Every resulting coefficient is $q$-integral. Indeed, the factor $w^R$
clears any pole at $w=0$; at a nonzero pole, $E_{a,r}$ has order at most
$R$ and differentiating $w/(n'+\delta-w)$ produces order at most $2d+1$;
the factors of $P_b$ cancel every denominator of either kind whose
constant term is divisible by $q$, and all remaining denominators invert
as power series over $\mathbb Z_q$.

To read off the effect on $\Delta_m$, take the rows of $\Delta_m$ across
all $C$ columns and adjoin the standard basis rows corresponding to the
columns outside $\Delta_m$. The resulting $C\times C$ matrix has
determinant $\pm\Delta_m$, and the adjoined rows stay $q$-integral under
the column transformation because $P_b\in\mathbb Z_q[w]$. At each $b$,
multiplication by $P_b(w)$ modulo $w^{B+R}$ acts as a triangular matrix
whose $B+R$ diagonal entries all equal $P_b(0)$. Therefore
\begin{equation}\label{m:charge}
 \big(-v_q(\Delta_m)\big)_+
   \le (B+R)\sum_{b=1}^m
                  \sum_{\nu\in\mathcal R_b}v_q(\nu).
\end{equation}

For any integer $h\ge1$, at most $4m/q^h$ nonzero integers of the form
$b\pm a$ ($1\le a\le m$) are divisible by $q^h$ before multiplicities.
For $\delta\in\{1/3,2/3\}$ the numerators $3(n'+\delta)$ are distinct
positive integers less than $3l_0$, and for $\delta\in\{1/4,3/4\}$ the
numerators $4(n'+\delta)$ are distinct positive integers less than
$4l_0$. Thus at most $7l_0/q^h$ endpoint arguments have $q$-adic
valuation at least $h$. By Chebyshev's estimate
$\sum_{q\le y}\log q\ll y$, partial summation and convergence of
$\sum_{h\ge2}q^{-h}$ give
\[
 \sum_{\substack{q>m/B,\ h\ge1\\ q^h\le 4m}}
                      \frac{\log q}{q^h}\ll\log(2B).
\]
Inserting this into \eqref{m:charge} shows that the primes $q>m/B$
contribute
\[
 \ll (B+R)m\big(Rm+(2d+1)l_0\big)\log(2B)
 \ll Bm^2\log(2J),
\]
using $l_0\le2m/k$ for large $m$ and $k\gg d$. Notice that the parameter
$e$ does not enter the cost of this column transformation.
\end{proof}

\subsection{Choice of parameters and completion of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:affine}]
Let $\mathcal P=\{p:(z_{j,p})_{j\in T}\in V(\mathbb F_p)\}$. For large
$x>0$, set
\[
 m=\left\lceil\frac{8x}{dR}\right\rceil.
\]
For every prime $p\in\mathcal P$ with $p\le x$ satisfying
\eqref{m:prime}, Lemmas~\ref{m:modprank} and~\ref{m:short} give
\[
 \operatorname{rank}_{\mathbb F_p}(\Gamma M')
 \le r_*+ep+2e(R+1)m+\frac{N}{16}.
\]
Since $ep\le ex\le deRm/8=N/8$ and $2e(R+1)m\le N/16$ (as $d\ge1024$),
the rank of the minor $\Delta_m$ modulo $p$ falls below its order
$r_*+\lfloor 15N/16\rfloor$ by at least $N/2$ once $m$ is large.
Lifting elementary row operations from $\mathbb F_p$ to $\mathbb Z_p$
and factoring $p$ out of each row that vanishes modulo $p$ yields
$v_p(\Delta_m)\ge N/2$.

The primes excluded by \eqref{m:prime} contribute at most
$O(m)+O_{J,V,H}(1)$ to $\sum_{p\le x}\log p$. Applying
Lemma~\ref{m:height}, we find that for all sufficiently large $x$,
\[
 \sum_{\substack{p\in\mathcal P\\ p\le x}}\log p
       \ll m+\frac{Bm^2\log(2J)}{N}.
\]
Discarding primes $p\le\sqrt x$ (for which the count is negligible), we
have $\log p\ge\frac12\log x$ on the remainder. Using the prime number
theorem together with $N=deRm$ and $m\asymp x/(dR)$ yields
\begin{equation}\label{m:density}
 \overline d(\mathcal P)
          \ll \frac1d+\frac{J\log(2J)}{d^2e}.
\end{equation}

Finally, set $\theta=c_*=1/(1000R)$ and choose
\[
 d=\left\lfloor\frac{\theta J}{H+s}\right\rfloor,\qquad
 e=\min\left(d,\left\lceil\frac{H+s}{H}\right\rceil\right).
\]
We may assume that the right-hand side of \eqref{m:affine} without the
implied constant is at most one, as otherwise the bound is trivial. This
forces
\[
 H\le\left(\frac{J}{\log(2J)}\right)^{1/2},\qquad
 s\le\left(\frac{J^2}{\log(2J)}\right)^{1/3},
\]
so $d\to\infty$ uniformly as $J\to\infty$ (in particular $d\ge1024$ for
large $J$). From the definitions of $d$ and $e$ we have $Hde\le2\theta J$
and, by \eqref{m:cost}, $|D|\le 3sd+L+e\le5\theta J$. Both \eqref{m:room}
and $B+R+2d\le J$ therefore hold for all sufficiently large $J$.

If $e<d$, then $e\asymp(H+s)/H$, so $J/(d^2e)\ll H(H+s)/J$. If $e=d$,
then using $H\le J$ we obtain
\[
 \frac{J}{d^2e}\ll\frac{(H+s)^3}{J^2}
       \ll\frac{H^2}{J}+\frac{s^3}{J^2}.
\]
Since $1/d\ll(H+s)/J$, substituting either case into \eqref{m:density}
completes the proof of Theorem~\ref{thm:affine}.
\end{proof}
\section{Linear independence and simultaneous nonvanishing}
\label{sec:deductions}

In this final section we deduce Theorems~\ref{thm:B} and~\ref{thm:C}
from Theorem~\ref{thm:affine}. Working directly in a quotient ring
attached to an arbitrary set of primes of positive upper relative
density yields a stronger restriction principle
(Proposition~\ref{prop:restrict}), which we then combine with
Theorem~\ref{thm:A} to treat products $uz_j$ with a prescribed factor
$u$ in the span of $1,z_3,z_5$.

\subsection{Restriction to a set of primes}
Let $E$ be any set of primes with upper relative density
$\eta=\overline d(E)>0$, and consider the quotient ring
\[
 \mathcal D_E=\left(\prod_{p\in E}\mathbb F_p\right)\Big/
       \{x:\overline d\{p\in E:x_p\ne0\}=0\}.
\]
Because a finite union of sets of upper density zero still has upper
density zero, the denominator is an ideal of $\prod_{p\in E}\mathbb F_p$.
Restriction of coordinates induces a natural $\mathbb Q$-algebra
homomorphism $\mathcal A\to\mathcal D_E$, and we denote an element of
$\mathcal A$ and its image in $\mathcal D_E$ by the same symbol. Let
$c_*$ be the absolute constant of Theorem~\ref{thm:affine}, and set
\[
 I=I_J\cap(c_*J,J],\qquad
 R_\eta=\left(\frac{\eta J}{\log(2J)}\right)^{1/2},\qquad
 T_\eta=\left(\frac{\eta J^2}{\log(2J)}\right)^{1/3}.
\]

\begin{proposition}\label{prop:restrict}
For all sufficiently large $J$ depending on $\eta$, we have
\begin{equation}\label{eq:restrictedrank}
 \dim_{\mathbb Q}\langle 1,z_j:j\in I\rangle_{\mathcal D_E}
          \gg R_\eta.
\end{equation}
There is an absolute constant $c>0$ such that every $\mathbb Q$-vector
subspace $U\subseteq\mathcal D_E$ with
\[
 \dim_{\mathbb Q} U\le c\,\frac{\eta^{2/3}J^{1/3}}{\log^{2/3}(2J)}
\]
satisfies
\begin{equation}\label{eq:restrictedcount}
 \#\{j\in I:z_j\notin U\}\gg T_\eta.
\end{equation}
Both implied constants are absolute.
\end{proposition}

\begin{proof}
Let $H$ denote the dimension on the left of \eqref{eq:restrictedrank}.
Extend $1$ to a $\mathbb Q$-basis of
$\langle 1,z_j:j\in I\rangle_{\mathcal D_E}$ by adjoining $H-1$
elements, and pick a representative in $\prod_{p\in E}\mathbb F_p$ for
each of these elements. Expressing each $z_j$ ($j\in I$) in this basis
defines a rational affine map $\mathbb Q^{H-1}\to\mathbb Q^I$ whose
image is a rational affine subspace $V\subseteq\mathbb Q^I$ of
dimension at most $H-1$. For each $p\in E$, evaluating the reduction of
this map modulo $p$ at the $p$-components of the chosen representatives
recovers $(z_{j,p})_{j\in I}$ outside a finite union of sets of upper
density zero, since $J$ is fixed. Hence
$(z_{j,p})_{j\in I}\in V(\mathbb F_p)$ on a subset of $E$ of upper
relative density at least $\eta$. Applying Theorem~\ref{thm:affine}
with $L=c_*J$ and $s=0$ yields
\[
 \eta\ll \frac{H^2\log(2J)}{J},
\]
which gives \eqref{eq:restrictedrank}.

To prove \eqref{eq:restrictedcount}, let $S=\{j\in I:z_j\notin U\}$ and
put $s=|S|$. On the remaining coordinates $T=I\setminus S$, expressing
each $z_j$ in a $\mathbb Q$-basis of $U$ produces a rational linear
subspace $V\subseteq\mathbb Q^T$ of dimension at most $\dim_{\mathbb Q}U$
such that $(z_{j,p})_{j\in T}\in V(\mathbb F_p)$ on a set of primes of
upper relative density at least $\eta$. Applying
Theorem~\ref{thm:affine} with $H=1+\dim_{\mathbb Q}U$ gives
\begin{equation}\label{eq:count}
 \eta\ll\log(2J)\left(\frac{H(H+s)}{J}+\frac{s^3}{J^2}\right).
\end{equation}
Suppose towards a contradiction that $s\le c\,T_\eta$. For fixed
$\eta>0$, the hypothesis on $\dim_{\mathbb Q}U$ implies that the term
$H^2\log(2J)/J$ tends to zero as $J\to\infty$, the cross term
$Hs\log(2J)/J$ is at most $c^2\eta+o_\eta(1)$, and the cubic term
$s^3\log(2J)/J^2$ is at most $c^3\eta$. Choosing the absolute constant
$c>0$ sufficiently small contradicts \eqref{eq:count} for all
sufficiently large $J$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:B} and~\ref{thm:C}]
Take $E$ to be the set of all primes, so that $\eta=1$. Any
$\mathbb Q$-linear relation in $\mathcal A$ persists under the
homomorphism $\mathcal A\to\mathcal D_E$, and the image of any fixed
finite-dimensional $\mathbb Q$-subspace $U\subseteq\mathcal A$
satisfies the dimension bound in Proposition~\ref{prop:restrict} for
all sufficiently large $J$. Both theorems therefore follow directly
from \eqref{eq:restrictedrank} and \eqref{eq:restrictedcount}.
\end{proof}

\subsection{Products with a prescribed factor}
Because the ring $\mathcal A$ has zero divisors, a dimension or
counting estimate for a family of elements in $\mathcal A$ does not
automatically survive multiplication by a nonzero element. Working in
$\mathcal D_E$ for a set of primes on which the multiplier is nonzero
circumvents this obstacle for any fixed nonzero element of
$\mathbb Q+\mathbb Q z_3+\mathbb Q z_5$.

\begin{corollary}\label{cor:product}
Let $u=c_0+c_3z_3+c_5z_5$ with $(c_0,c_3,c_5)\in\mathbb Q^3\setminus\{0\}$.
Then as $J\to\infty$,
\[
 \dim_{\mathbb Q}\langle uz_j:j\in I\rangle_{\mathcal A}
                 \gg \left(\frac{J}{\log J}\right)^{1/2}.
\]
For every fixed finite-dimensional $\mathbb Q$-subspace
$U$ of $\mathcal A$,
\[
 \#\{j\in I:uz_j\notin U\}\gg \left(\frac{J^2}{\log J}\right)^{1/3}
\]
for all sufficiently large $J$. In particular, for
$\gg (J^2/\log J)^{1/3}$ odd integers $j\le J$, the primes $p$ with
$p\nmid B_{p-5}B_{p-j}$ have positive upper relative density.
\end{corollary}

\begin{proof}
Let $E=\{p:u_p\ne0\}$. By the fixed-coefficient case of
Theorem~\ref{thm:A}, we have
$\overline d(E)\ge\underline d(E)\ge 0.02811414$. In the ring
$\mathcal D_E$, multiplication by $u$ is invertible, with inverse
represented by $(u_p^{-1})_{p\in E}$. Applying \eqref{eq:restrictedrank}
and omitting $1$ at a cost of at most one dimension yields the first
estimate in $\mathcal D_E$, and hence in $\mathcal A$. For the second,
apply \eqref{eq:restrictedcount} to $u^{-1}$ times the image of $U$ in
$\mathcal D_E$. Taking $u=z_5$ and $U=0$ gives the final statement,
since $z_5z_j\ne0$ in $\mathcal D_E$ means that $p\nmid B_{p-5}B_{p-j}$
on a set of primes of positive upper relative density.
\end{proof}

In the special case $u=z_5$, each product $z_5z_j$ belongs to
$\mathcal Z_{\mathcal A,j+5}$. Indeed, expanding the product
$h(4,1)h(j-1,1)$ by ordering the four summation variables and combining
exponents when variables coincide expresses $h(4,1)h(j-1,1)$ as a
$\mathbb Q$-linear combination of sums $h(\mathbf k)$ of weight $j+5$,
while \eqref{eq:depth} gives $h(4,1)h(j-1,1)=5jz_5z_j$. Corollary~\ref{cor:product}
thus produces the same dimension lower bound using only even weights
and only products carrying the common weight-five factor $z_5$.

\section*{Use of artificial intelligence}
AIs were used to help locate relevant literature, discuss and explore
proof strategies with the author, polish and revise the manuscript, and
assist in checking mathematical arguments and computations. The author
has independently checked and understood all mathematical arguments and
takes responsibility for the content of the manuscript.

\clearpage
\pdfbookmark[1]{References}{bib}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\bigskip
\noindent\textsc{Junrong Luo}\\
School of Mathematics and Statistics, Wuhan University, Wuhan 430072, China\\
\textit{E-mail address}\quad\href{mailto:junrong_luo@whu.edu.cn}{\texttt{junrong\_luo@whu.edu.cn}}

\begin{thebibliography}{10}

\bibitem{Bachmann}
H.~Bachmann, \emph{There are infinitely many non-{Wolstenholme} and
  non-{Wieferich} primes}, Preprint, 2026,
  \href{https://arxiv.org/abs/2612.09531}{arXiv:2612.09531}.

\bibitem{Fischler}
S.~Fischler, \emph{Linear independence of odd zeta values using {Siegel}'s
  lemma}, J. Lond. Math. Soc. (2) \textbf{113} (2026), no.~4, Paper No. e70535.

\bibitem{Herbrand}
J.~Herbrand, \emph{Sur les classes des corps circulaires}, J. Math. Pures Appl.
  (9) \textbf{11} (1932), 417--441.

\bibitem{Hoffman}
M.~E. Hoffman, \emph{Quasi-symmetric functions and mod {$p$} multiple harmonic
  sums}, Kyushu J. Math. \textbf{69} (2015), no.~2, 345--366.

\bibitem{KZ}
M.~Kaneko and D.~Zagier, \emph{Finite multiple zeta values}, to appear in
  \emph{Proceedings of the 17th MSJ-SI Conference on Modular Forms and Multiple
  Zeta Values}, Adv. Stud. Pure Math.,
  \href{https://www2.math.kyushu-u.ac.jp/~mkaneko/papers/FMZV.pdf}{author's
  manuscript}.

\bibitem{Matsusaka}
T.~Matsusaka, \emph{One of the numbers {$Z_{\mathcal A}(3)$} and {$Z_{\mathcal
  A}(5)$} is non-zero}, Preprint, 2026,
  \href{https://arxiv.org/abs/2611.36287}{arXiv:2611.36287}.

\bibitem{McIntosh}
R.~J. McIntosh, \emph{On the converse of {Wolstenholme}'s theorem}, Acta Arith.
  \textbf{71} (1995), no.~4, 381--389.

\bibitem{Ogarko}
V.~Ogarko, \emph{More than one quarter of primes are non-{Wolstenholme}},
  Preprint, 2026, \href{https://arxiv.org/abs/2612.34727}{arXiv:2612.34727}.

\bibitem{Ribet}
K.~A. Ribet, \emph{A modular construction of unramified {$p$}-extensions of
  {$\mathbb Q(\mu_p)$}}, Invent. Math. \textbf{34} (1976), no.~3, 151--162.

\bibitem{BR}
T.~Rivoal, \emph{La fonction z{\^e}ta de {Riemann} prend une infinit{\'e} de
  valeurs irrationnelles aux entiers impairs}, C. R. Acad. Sci. Paris S{\'e}r.
  I Math. \textbf{331} (2000), no.~4, 267--270.

\bibitem{Seki}
S.~Seki, \emph{Regular primes, non-{Wieferich} primes, and finite multiple zeta
  values of level {$N$}}, Integers \textbf{24} (2024), Paper No. A22, 14 pp.

\bibitem{SekiBasis}
S.~Seki, \emph{On {Zhao}'s conjectural basis for finite multiple zeta values},
  Preprint, 2026, \href{https://arxiv.org/abs/2611.18536}{arXiv:2611.18536}.

\bibitem{Sharifi}
R.~Sharifi, \emph{Iwasawa theory: a climb up the tower}, Notices Amer. Math.
  Soc. \textbf{66} (2019), no.~1, 16--26.

\bibitem{Tuma}
O.~Tuma, \emph{Quantitative avoidance of rational values by finite zeta
  residues: {P}ole cancellation, reflection and {Schur} complements in a
  determinant method}, Preprint, 2026,
  \href{https://doi.org/10.5281/zenodo.24615455}{Zenodo,
  doi:10.5281/zenodo.24615455}.

\bibitem{Zhao2008}
J.~Zhao, \emph{Wolstenholme type theorem for multiple harmonic sums}, Int. J.
  Number Theory \textbf{4} (2008), no.~1, 73--106.

\bibitem{Zhao2015}
J.~Zhao, \emph{Finite multiple zeta values and finite {Euler} sums}, Preprint,
  2015, \href{https://arxiv.org/abs/1507.04917}{arXiv:1507.04917}.

\end{thebibliography}
\end{document}